\documentclass[11pt,reqno]{amsart}
\usepackage[letterpaper,textwidth=5.95in,textheight=8.95in,centering]{geometry}
\usepackage[T1]{fontenc}
\usepackage{newtxtext}
\usepackage{mathtools}
\usepackage{newtxmath}
\usepackage{microtype,booktabs,array,xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\definecolor{trackred}{RGB}{158,67,30}
\definecolor{inkblue}{RGB}{19,65,101}
\usepackage[colorlinks=true,linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue,
  pdftitle={Minimum stretch factors in genera three through nine},pdfauthor={Yao Xu}]{hyperref}
\ifdefined\pdfomitinfodict
  \pdftrailerid{}
  \makeatletter
  \immediate\pdfobj{<< /Title (\@pdftitle) /Author (\@pdfauthor) >>}
  \pdftrailer{/Info \the\pdflastobj\space 0 R}
  \makeatother
\fi
\usepackage{bookmark}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F_2}
\newcommand{\Mod}{\operatorname{Mod}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\code}[1]{\mbox{\small\ttfamily\detokenize{#1}}}

\newcommand{\octicP}{X^8-X^7+X^6-X^5-X^4-X^3+X^2-X+1}
\newcommand{\twelfthQ}{X^{12}-2X^7-2X^6-2X^5+1}
\newcommand{\cover}{\widetilde S}
\title{Minimum stretch factors in genera three through nine}
\author{Yao Xu}
\address{Independent researcher}
\thanks{ORCID \href{https://orcid.org/0009-0002-9474-642X}{0009-0002-9474-642X}.
  This paper is licensed under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.}
\date{}

\begin{document}
\begin{abstract}
We determine the least stretch factor of an orientation-preserving
pseudo-Anosov homeomorphism of a closed orientable surface in each
genus from three through nine. Known examples realize all seven
values, so the problem is to rule out smaller ones even when the
invariant foliations are nonorientable. On the double cover that
orients the foliations, the stretch factor becomes an eigenvalue
on first homology. Comparing the Lefschetz numbers of the two lifts
of each iterate lets us count regular periodic orbits according to
whether the return preserves or reverses a local orientation of the
foliation. We test the resulting finite lists of homology actions
and singular orbits on further covers and on a train track, where
the same traces constrain how paths turn at switches and wind around
punctures. The finite searches use exact arithmetic.
\end{abstract}
\maketitle

\section{Introduction}

The length of a shortest closed Teichm\"uller geodesic in the moduli
space of closed genus-\(g\) surfaces is the logarithm of the least
stretch factor of a pseudo-Anosov homeomorphism in genus \(g\).
We determine this least stretch factor for \(3\leq g\leq9\).
Let \(S_g\) be the closed orientable surface of genus \(g\geq2\).
A pseudo-Anosov homeomorphism \(f\) preserves two transverse singular
measured foliations and scales their transverse measures by
\(\lambda(f)>1\) and its reciprocal. Write \(\delta_g\) for the least
\(\lambda(f)\) among orientation-preserving pseudo-Anosov homeomorphisms
of \(S_g\). The foliations are either both orientable or both
nonorientable, and we allow both possibilities.

Farb \cite[\S7.1, Problem~7.3]{Farb} asked for explicit values of
\(L(\Mod_g)=\log\delta_g\) in small genus. Cho and Ham \cite{CH}
determined \(\delta_2\), and we give the next seven values.

\begin{theorem}\label{thm:main}
For \(3\leq g\leq9\), the minimum \(\delta_g\) is the largest real zero
\(\beta_g\) of the polynomial \(K_g\) in Table~\ref{tab:answers}.
In particular the shortest closed Teichm\"uller geodesic in the moduli
space of closed genus-\(g\) surfaces has length \(\log\beta_g\).
\end{theorem}

\begin{table}[htbp]
\caption{Minimum stretch factors. Each decimal is a strict lower
endpoint. Adding \(10^{-12}\) gives a strict upper endpoint.}
\label{tab:answers}
\centering\small
\renewcommand{\arraystretch}{1.13}
\begin{tabular}{cll}
\toprule
\(g\)&\(K_g(X)\)&\(\beta_g\)\\
\midrule
3 & \(X^6-X^4-X^3-X^2+1\) & 1.401268367939\\
4 & \(X^{10}-X^8-X^5-X^2+1\) & 1.261230961137\\
5 & \(X^{14}-X^8-X^7-X^6+1\) & 1.148794692687\\
6 & \(X^{16}-X^9-X^8-X^7+1\) & 1.128760868070\\
7 & \(X^{14}+X^{13}-X^9-X^8-X^7-X^6-X^5+X+1\) & 1.115481109456\\
8 & \(X^{28}-X^{18}-X^{17}-X^{11}-X^{10}+1\) & 1.104039264664\\
9 & \(X^{18}+X^{17}-X^{13}-X^{12}-X^9-X^6-X^5+X+1\) & 1.092824687469\\
\bottomrule
\end{tabular}
\end{table}

\subsection{The upper bounds and the scope of the theorem}
Since all seven stretch factors had been attained by 2010, the
new assertion in each genus is the unrestricted lower bound.
The theorem does not address uniqueness of the minimizing conjugacy class.

Lanneau and Thiffeault \cite[Theorem~1.2 and Proposition~3.1]{LT}%
\footnote{Where the bibliography lists a preprint as well as a journal
article, theorem and page numbers refer to the preprint.}
realized \(\beta_3\) and proved minimality among maps with orientable
invariant foliations. Hironaka's class \((3,4)\) gives another realization
\cite[Corollary~3.9 and Remark~4.3]{Hir}, while her class \((3,5)\)
realizes \(\beta_4\) with four five-prongs
\cite[Theorem~1.4 and Corollaries~3.6 and 3.9]{Hir}.

For genera five, six, seven and nine, Aaber and Dunfield
\cite[Tables~1.9--1.10, Theorem~6.2 and Corollary~6.3]{AD} and independently
Kin and Takasawa \cite[Theorems~1.6 and 1.12]{KT} give examples from
fillings of the Whitehead sister link exterior. In the notation of
\cite{KT}, the four pairs \((k,l)\) are respectively
\((7,1),(8,1),(9,2),(11,2)\), and the polynomial is
\[
 X^{2k}-X^{k+l}-X^k-X^{k-l}+1 .
\]
For \(l=2\) it equals \((X^4-X^3+X^2-X+1)K_g(X)\), and the extra
factor is positive above one. The genus-eight example is the class
\((18,17,7)\) of the magic manifold, with thirteen three-prongs and
one seventeen-prong \cite[Propositions~1.8(1) and 4.37(1)]{KT}.
The minima in the particular fibered families were studied in
\cite[Proposition~4.7]{Hir} and \cite[Proposition~4.26]{KT}.

\subsection{An earlier unrestricted lower bound}
For \(5\le g\le9\), results of Tsang and Hironaka--Tsang on
fully punctured maps already imply
\[
                \delta_g\ge b_g:=6.86^{1/(6g-6)} .
\]
To see how a bound for punctured surfaces applies here, puncture
at all singularities without changing the stretch factor \(\lambda\).
The prong sum bounds the number of singularities by \(4g-4\), so the
absolute Euler characteristic \(K\) of the punctured surface satisfies
\(K\le M:=6g-6\). Put \(\varphi=(1+\sqrt5)/2\).

If \(K<M\), then \(b_g^K\le 6.86^{47/48}<\varphi^4\).
In these genera Tsang's classification of maps with
\(\lambda^K\le\varphi^4\) \cite[Theorem~1.4 and Tables~1--2]{Tsang}
leaves only the once-punctured genus-five example, whose stretch
factor is Lehmer's number and hence exceeds \(b_5\).

If \(K=M\) and there is one puncture orbit, the mapping torus has
one cusp. For \(\lambda^K\le6.86\), Tsang
\cite[Theorem~1.8 and \S\S6.1--6.2]{Tsang} reduces the search to
veering triangulations with at most sixteen tetrahedra. Among the
entries with first Betti number one in his \code{betti_one_compile.txt},
all eighteen below \(6.86\) have \(K\le9\), whereas \(M\ge24\) here.
For higher first Betti number the one-cusp minima in the census
exceed \(17\), so neither case gives \(\lambda<b_g\).

Finally let \(K=M\) with at least two puncture orbits. Hironaka
and Tsang \cite[Theorem~1.9, journal p.~1267]{HT} bound \(\lambda\) below by the
largest real zero of \(X^M-X^{M/2}(X+1+X^{-1})+1\).
At \(X=b_g\) this polynomial is negative, since \(b_g>1.04\) and
\[
 \sqrt{6.86}+1/\sqrt{6.86}<1+1.04+1/1.04<1+b_g+b_g^{-1}.
\]
Theorem~\ref{thm:main} raises the lower bound to the previously
attained value in each genus.

\subsection{Orientable foliations and other restrictions}
The known bounds for orientable invariant foliations allow us to
concentrate on nonorientable foliations in genera three through eight.
Indeed, writing \(\delta_g^+\) for the minimum under the orientability
restriction, we have \(\delta_g^+\geq\beta_g\) for \(3\leq g\leq8\)
by Lanneau and Thiffeault \cite[Theorems~1.2 and 1.3]{LT}.
Their lower bounds for \(g=3,7\) equal the entries of
Table~\ref{tab:answers}, with equality in the orientable case for \(g=7\)
proved in \cite[Theorem~1.13]{AD} and \cite[Corollary~1.13]{KT}.
For \(g=4\) the orientable minimum is the largest real zero of
\(X^8-X^5-X^4-X^3+1\), above \(1.28\).
The genus-five orientable minimum is Lehmer's number, above \(1.176\).
Guo \cite[Theorem~1.2 and Corollary~1.3]{Guo} excluded Lehmer's
number in orientable genus six and identified
\(\delta_6^+\approx1.2018905\) as the largest real zero of
\(X^{12}-X^9-X^7+X^6-X^5-X^3+1\).
Hironaka \cite[Corollary~1.6]{Hir}
proved \(\delta_8^+=\beta_6\).
We give a degree-eighteen bound in Section~\ref{sec:nine} which covers
the orientable case in genus nine as well.

Boissy and Lanneau \cite[Theorems~1.7--1.8 and Tables~1--2]{BL}
computed minima for strata of Abelian differentials in genus
three and for several strata in genus four.

The hyperelliptic minimum is strictly above \(\beta_g\) throughout
our range, as one sees by passing to the quotient sphere with \(n=2g+2\) marked
points. If one of the marks is fixed, the quotient gives an
\((n-1)\)-strand braid. Otherwise, since the Lefschetz number of
the completed sphere map is two, we can puncture at an unmarked
fixed point to obtain an \(n\)-strand braid with the same stretch
factor \cite[\S2.3]{TZ}.
In genus three the sphere has eight marked points. With a specified
point fixed the minimum is the seven-strand braid value, about
\(1.46557\), whereas the unrestricted sphere minimum is the
eight-strand value, about \(1.41345\)
\cite[Theorem~1.1]{LTbraids}, \cite[\S\S1.1 and 2.3]{TZ}.
Both exceed \(\beta_3\). For \(4\le g\le9\), Tsang and Zeng
\cite[Theorem~1.1]{TZ} give \(\lambda^r\ge(2+\sqrt3)^2\) for
either strand count \(r\). Indeed, \(14.5>(2+\sqrt3)^2\), and
the alternative polynomial bound has a root \(x>1\) satisfying
\(x^{r/2}+x^{-r/2}=2(x^a+x^{-a})\ge4\) for
\(a\in\{1/2,1,2\}\). Thus \(\lambda^n\ge(2+\sqrt3)^2\), while
the upper endpoints in Table~\ref{tab:answers} give \(\beta_g^n<13\)
in these six genera. Tsang and Zeng
\cite[Corollary~1.4]{TZ} determine the exact hyperelliptic
minima in genera seven and nine.

\subsection{Strategy}
We will use the same homology data twice, first to count periodic
orbits and then to constrain the way a map can carry paths on the
surface (Figure~\ref{fig:route}). Suppose \(1<\lambda(f)<\beta_g\)
and that the orientable case has been removed. Passing to the
orientation double cover makes the expanding eigenclass visible
in cohomology. Each iterate has two lifts, and their Lefschetz
numbers together distinguish regular orbits whose return preserves
a local orientation of the foliation from those whose return reverses
it. This builds on the homological approach of \cite{LT,LTbraids}
and the use of the orientation cover by Dehornoy, Lanneau, Liechti
and Perroud \cite{DLLP} for the orientation-reversing problem.
On two further double covers the orbits must also account for the
action on the sheets. Reciprocity of the homology polynomials
forces the later sums of sheet signs from a short initial list.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  font=\small, align=center,
  box/.style={draw=inkblue!75, rounded corners=2pt, line width=.55pt,
    inner xsep=4pt,inner ysep=5pt,minimum width=6.25cm,fill=inkblue!3},
  link/.style={-{Stealth[length=2mm]},draw=inkblue,line width=.7pt}]
\node[box] (hom) at (-3.38,0)
  {\textbf{Homology of the cover}\\
   Traces of the two actions with\\polynomials \(A\) and \(B\)};
\node[box] (sing) at (3.38,0)
  {\textbf{Singular orbits}\\
   Periods, prong counts and\\orders of the return rotations};
\node[box,minimum width=13.01cm,fill=inkblue!7] (list) at (0,-2.16)
  {\textbf{A finite list of possible data}
   \quad \S\S\ref{sec:orientation}--\ref{sec:finite}\\
   Subtract the singular indices from the two Lefschetz numbers.\\
   Keep a row only if both counts of regular orbits are nonnegative integers.};
\node[box,minimum height=1.86cm] (aux) at (-3.38,-4.58)
  {\textbf{Auxiliary covers}\quad \S\ref{sec:auxiliary}\\
   Can the orbits be assigned sheet signs\\
   consistent with reciprocity and\\
   strict dominance?};
\node[box,minimum height=1.86cm] (track) at (3.38,-4.58)
  {\textbf{Train tracks}\quad \S\ref{sec:track}\\
   Can edge images realize the signed\\
   and unsigned walk counts and respect\\
   the turns and peripheral circuits?};
\foreach \a/\b in {hom/aux,sing/track}{
  \draw[link] (\a.south) -- (\a.south |- list.north);
  \draw[link] (\b.north |- list.south) -- (\b.north);
}
\end{tikzpicture}
\caption{How to read the exclusions in Sections~\ref{sec:small}--\ref{sec:nine}.
Read down to the finite list, then follow either branch. Where both
tests apply, failure of either one rules out the row, so their order
can vary with the genus.}
\label{fig:route}
\end{figure}

On a standardly embedded train track of Hironaka and Tsang
\cite{HT}, the traces give counts of closed walks with and without
signs. For example, following a cycle of directions from one
direction of an edge to the opposite direction of that edge gives a
negative walk. Its length constrains the positions of other such
pairs, allowing us to test the turns in edge images even when the
number of possible transition matrices is large. In genus three we
use the words around punctures, in part following the periodic-word
method of Guo \cite[Proposition~6.4 and \S7]{Guo}.

Sections~\ref{sec:orientation}--\ref{sec:track} give the common
reductions, which we then apply in increasing genus.
Section~\ref{sec:replay} describes the computations and the separate
arithmetic proofs.

\section{The orientation cover and the two indices}\label{sec:orientation}

We first show how the action on homology determines the numbers of
regular periodic orbits once the singular orbits are specified. The
distinction between the two kinds of regular return will be essential
when we pass to further covers.

Let \(S=S_g\) and let \(f\colon S\to S\) be orientation preserving
and pseudo-Anosov, with nonorientable invariant foliations and
stretch factor \(\lambda\). A singularity of order \(e\) has \(p=e+2\)
prongs in each foliation. To record the singular orbits we use a
\emph{profile}, a list of triples \((l,p,d)\) giving the orbit length,
the prong count and the order of the prong rotation on first return.
Since the rotation advances by a fixed step modulo \(p\),
\(d\) divides \(p\). The index formula for the foliation gives
\[
       \sum l(p-2)=4g-4,\qquad s=\sum_{p\ \mathrm{odd}}l.
\]
In particular, the number \(s\) of odd-pronged points is even.
Since \(p\ge3\), we obtain a finite list of all possible profiles by
generating multisets of triples subject to these conditions and
allowing every divisor \(d\mid p\).

\subsection{The two homology polynomials}
To find the stretch factor in homology, we need to orient the
foliations. Choosing a local orientation of the unstable foliation
and completing over the singularities gives a connected double cover
\(\cover\to S\). Around an odd-pronged point a circuit exchanges
the two choices, while around an even-pronged point it preserves
them. The cover therefore branches precisely at the set \(O\) of
odd-pronged points, as illustrated in Figure~\ref{fig:lifts}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  font=\small,
  projection/.style={-{Stealth[length=1.9mm]},line width=.6pt},
  disk/.style={draw=inkblue!42,fill=inkblue!3,line width=.45pt},
  ray/.style={line width=.95pt,inkblue},
  arrow/.style={-{Stealth[length=1.7mm,width=1.55mm]},line width=.85pt,inkblue}]
% Centre, number of rays here, number downstairs, orientation of the first ray.
% Zero denotes an unoriented foliation on the base.
\foreach \xx/\yy/\num/\baseprongs/\sense in {0/1.76/6/3/1,5.05/1.76/4/4/1,8.35/1.76/4/4/-1,
                                   0/-1.76/3/3/0,6.70/-1.76/4/4/0}{
  \begin{scope}[shift={(\xx,\yy)}]
    \draw[disk] (0,0) circle[radius=1.10];
    \pgfmathtruncatemacro{\last}{\num-1}
    \foreach \i in {0,...,\last}{
      \pgfmathsetmacro{\ang}{360*\i/\num}
      \pgfmathtruncatemacro{\prong}{mod(\i,\baseprongs)}
      \pgfmathtruncatemacro{\signray}{\sense*(1-2*mod(\i,2))}
      \draw[ray] (0,0) -- (\ang:.80);
      \ifnum\signray=1
        \draw[arrow] (\ang:.20) -- (\ang:.64);
      \else\ifnum\signray=-1
        \draw[arrow] (\ang:.78) -- (\ang:.31);
      \fi\fi
      \node[font=\footnotesize,inner sep=0pt] at (\ang:.955) {\(\prong\)};
    }
    \fill (0,0) circle[radius=1.45pt];
  \end{scope}
}
\node[font=\small\bfseries] at (0,3.27) {Odd prong count};
\node[font=\small\bfseries] at (6.70,3.27) {Even prong count};
\node at (-2.32,1.76) {\(\cover\)};
\node at (-2.32,-1.76) {\(S\)};
\draw[inkblue!32] (2.76,-2.86) -- (2.76,3.40);
\draw[projection] (0,.52) -- (0,-.52)
  node[midway,right=3pt] {branched};
\draw[projection] (5.36,.54) -- (6.14,-.69);
\draw[projection] (8.04,.54) -- (7.26,-.69);
\node at (6.70,.20) {unbranched};
\end{tikzpicture}
\caption{Prongs of one foliation on the orientation cover.
Match each numbered prong below to its two lifts above.
For \(p=3\) the lifts are opposite rays at one point, whereas for
\(p=4\) they lie at different points. The small arrows show the
orientations upstairs, reversed by the deck involution.}
\label{fig:lifts}
\end{figure}

Write \(\tau\) for the deck involution and \(F\) for the lift of
\(f\) preserving the orientations of the lifted foliations. Both
preserve the surface orientation, and \(F\) commutes with \(\tau\).
We can thus study its action on the two eigenspaces separately.

\begin{lemma}\label{lem:homology}
The characteristic polynomials \(A,B\) of \(F_*\) on the \(+1,-1\)
eigenspaces of \(\tau_*\) in \(H_1(\cover;\Q)\) are monic integral
reciprocal polynomials of degrees \(2g\) and \(2g-2+s\), respectively.
The polynomial \(A\) is the homology polynomial of \(f\) on \(S\).
The number \(\lambda\) is a simple root of \(B\), and every other
root of \(AB\) has strictly smaller modulus.
\end{lemma}

\begin{proof}
Riemann--Hurwitz gives genus \(2g-1+s/2\) upstairs, while transfer
identifies the invariant summand with \(H_1(S;\Q)\). To see the
latter assertion in the branched case, first apply transfer off
the branch locus. Filling kills the peripheral classes, and transfer
takes each peripheral class to the sum of its lifts, with just one
lift at a branch point. Since taking invariants over \(\Q\) is exact
by averaging, the identification survives filling. This gives both
dimension statements.

Because \(\tau\) preserves the intersection pairing, the two summands
are orthogonal and the restriction to each is nondegenerate. On each
summand \(F_*\) is therefore symplectic and preserves the lattice
obtained by intersecting with integral homology, which proves
reciprocity and integrality.

The oriented measured foliation with expanding transverse measure
gives a \(\lambda\)-eigenclass in cohomology. The deck involution
negates it, so \(\lambda\) occurs on the anti-invariant summand.
Simplicity and strict dominance on the connected cover follow from
Band and Boyland \cite[Lemma~4.3(b)]{BB}.
\end{proof}

For a homology action \(J\) as in the lemma, reciprocity gives
\(\det(XI-J)=\det(I-XJ)\), a form we will use when taking logarithmic
derivatives at zero.

\subsection{Local contributions}
To separate the two kinds of regular return, we compare the fixed
point indices of the two lifts of \(f^k\). Writing \(t_k\) for the
\(k\)th Newton sum, put \(a_k=t_k(A)\), \(b_k=t_k(B)\). The lifts
agree on the invariant summand and differ by a sign on the other,
so their Lefschetz numbers are
\begin{equation}\label{eq:lefschetz}
 L_k^+=L(F^k)=2-a_k-b_k,\qquad
 L_k^-=L(\tau F^k)=2-a_k+b_k .
\end{equation}
At a fixed point with \(p'\) prongs the local index is \(1-p'\) if
the prongs are fixed and \(1\) if they move, a rule that includes
regular points on setting \(p'=2\) \cite[Example~5.1, p.~853]{JWW}.

An orbit of length \(l\) with \(p\) prongs contributes zero to both
sums unless \(l\mid k\). Since the surface orientation is preserved,
the first return rotates the prongs by some \(r\) steps modulo \(p\).
For \(k=lq\) put \(j=qr\), so that the contributions \(s^+,s^-\)
of this orbit are given by
\begin{equation}\label{eq:indices}
\begin{array}{c|c|r@{\quad}r}
 \text{prongs} & \text{condition} & s^+ & s^-\\ \hline
 p\text{ odd}  & p\mid j & l(1-2p)&l\\
               & p\nmid j & l&l\\[2pt]
 p\text{ even} & p\mid j & 2l(1-p)&0\\
               & p\nmid j,\ j\text{ even} & 2l&0\\
               & j\text{ odd} & 0&2l
\end{array}
\end{equation}
The two panels of Figure~\ref{fig:lifts} explain the split in
\eqref{eq:indices}. For odd \(p\) the unique lift of a point has
\(2p\) prongs. Of the two residues above \(j\) modulo \(2p\), the
preferred lift uses the even one, which vanishes precisely when
\(p\mid j\), and the other lift uses the odd one. For even \(p\)
the prong orientations alternate on each of the two sheets,
so \(F^k\) fixes both points for even \(j\) and \(\tau F^k\) fixes
both for odd \(j\).

Taking the half-difference \(b_k=(L_k^--L_k^+)/2\) now has a useful
effect. Each regular fixed point of \(f^k\) contributes one to \(b_k\),
and each odd-pronged fixed singularity contributes the number of its
fixed prongs. If \(E_k\) is the sum of the even singularities'
contributions to \(b_k\), it follows that
\begin{equation}\label{eq:permutation}
 b_k-E_k=\sum_{d\mid k} D_d,\qquad D_d\in d\Z_{\geq 0}.
\end{equation}
Here \(D_d\) counts the objects of exact period \(d\) in the permutation
of regular points and of the individual prongs at odd singularities.

\subsection{Recovering regular orbits}
Keeping both Lefschetz numbers lets us recover the return signs
that the half-difference alone forgets. Let \(S_k^\pm\) be the sums
of \eqref{eq:indices} over singular orbits only, and write \(P_d,N_d\)
for the numbers of regular \emph{orbits} of least period \(d\) whose
return preserves or reverses the local foliation orientation,
respectively. A preserving regular fixed point has two fixed lifts
of index \(-1\) for \(F^k\), whereas a reversing one has two of
index \(1\) for \(\tau F^k\). Since a reversing return becomes
preserving upon an even iterate, we obtain
\begin{equation}\label{eq:regular}
\begin{aligned}
 S_k^+-L_k^+&=2\sum_{d\mid k}dP_d+
            2\sum_{\substack{d\mid k\\ k/d\ \mathrm{even}}}dN_d,\\
 L_k^--S_k^-&=2\sum_{\substack{d\mid k\\ k/d\ \mathrm{odd}}}dN_d .
\end{aligned}
\end{equation}
After accounting for the proper divisors, the second equation
determines \(N_k\) and the first determines \(P_k\). Thus a negative
or nonintegral answer for either count rules out the proposed data.

For the calculations it is convenient to express the same equations
directly in terms of the traces. The singular contributions \(U_k,V_k\)
to \(a_k-2,b_k\) are respectively \(-(S_k^++S_k^-)/2\) and
\((S_k^--S_k^+)/2\), so
\begin{equation}\label{eq:base}
 \begin{aligned}
 b_k-V_k&=\sum_{j\mid k}j(P_j+N_j),\\
 a_k-2-U_k&=\sum_{j\mid k}j(P_j+(-1)^{k/j}N_j).
 \end{aligned}
\end{equation}
For even \(p\) the rotation order in the profile already fixes the
parity of the rotation step. Indeed, a rotation of order \(d\) advances by \(p/d\) times
a unit modulo \(d\). If \(d\) is even the unit is odd, and if \(d\)
is odd then \(p/d\) is even. In either case the parity is that of
\(p/d\), so the profile suffices for all the index calculations.

To keep track of exact periods, write \(t_k=\sum_{j\mid k}\widehat t_j\)
for a sequence \(t_k\) and call \(\widehat t_k\) the primitive count,
in points. Divisor inversion of \eqref{eq:indices} gives a contribution
of \(lp\) at \(ld\) to \(\widehat V\) from a singular orbit, with the
following correction for even \(p\). If \(p/d\) is even, subtract
\(l\) at \(l\). If \(p/d\) is odd, add \(l\) at \(l\) and subtract
\(2l\) at \(2l\), adding contributions at coincident indices in
either case. In particular,
\(\widehat b_k-\widehat V_k=k(P_k+N_k)\).

\section{From traces to finite lists}\label{sec:finite}

The orbit equations give a finite search once we bound the
coefficients of \(A\) and \(B\). We call a profile together with
these two polynomials a \emph{row}. To see whether a row can come
from a map, we test the equations up to the periods in
Table~\ref{tab:parameters}. Because the conditions are necessary,
failure at even one period excludes a row, while stopping early
can only leave extra possibilities. The replay files give the
counts by number of odd-pronged points.

\subsection{Reciprocal polynomials}
We enumerate the polynomials one coefficient at a time, using
reciprocity to stop at the middle coefficient. Choose the rational
radius \(R\) in Table~\ref{tab:parameters} so that \(\lambda<R\).
For a homology polynomial \(P\) of degree \(2m\), let \(t_k=t_k(P)\)
be the sum of the \(k\)th powers of its roots, counted with
multiplicity. Strict dominance gives
\begin{equation}\label{eq:tracebound}
       |t_k|\leq \lfloor m(R^k+R^{-k})\rfloor .
\end{equation}
Indeed, choose in each reciprocal pair a root \(z\) with
\(1\leq |z|<R\) and use
\(|z^k+z^{-k}|\leq |z|^k+|z|^{-k}\).
The roots \(1,-1\), if present, have even multiplicity by reciprocity
and even degree.

\begin{table}[htbp]
\caption{Parameters for the polynomial and orbit tests. The last
two columns give the terminal periods. For \(g=4\) the radius
encloses the larger orientable minimum.}\label{tab:parameters}
\centering
\begin{tabular}{crcrr}
\toprule
\(g\)&\(10^6 R\)&translation for the reduced polynomial&
trace bounds&regular orbits\\
\midrule
3&1402000&see Section~\ref{sec:small}&48&24\\
4&1281000&\(33/16\)&50&40\\
5&1148795&\(101/50\)&100&40\\
6&1128761&\(R+R^{-1}\)&100&60\\
7&1115482&\(R+R^{-1}\)&100&72\\
8&1104040&\(R+R^{-1}\)&100&84\\
9&1092825&\(R+R^{-1}\)&100&96\\
\bottomrule
\end{tabular}
\end{table}

Write \(c_0=1\), and abbreviate a monic reciprocal polynomial by
\[
 P(X)=[c_1,\ldots,c_m](X)=X^{2m}+1+
  \sum_{i=1}^{m-1} c_i (X^{2m-i}+X^i)+c_m X^m .
\]
Try all integers \(t_k\) in \eqref{eq:tracebound} for \(1\le k\le m\),
retaining only integral coefficients in Newton's identities
\begin{equation}\label{eq:newton}
 c_k=-\frac{1}{k}\left(t_k+\sum_{j=1}^{k-1}c_j t_{k-j}\right).
\end{equation}
Once the earlier traces are fixed, integrality restricts the next
trace to an arithmetic progression of step \(k\). After completing
the polynomial by reciprocity, we apply the trace bounds through
the specified period and can also require \(P(R)>0\).

For \(g\ge4\) put \(P(X)=X^m Q(X+X^{-1})\), where
\[
 Q(Y)=c_m+\sum_{i=0}^{m-1} c_i T_{m-i}(Y),\qquad
 T_0=2,\quad T_1=Y,\quad T_{j+1}=YT_j-T_{j-1}.
\]
Each zero of \(Q\) has modulus less than \(R+R^{-1}\), which is at
most the translation \(z\) in Table~\ref{tab:parameters}. Factoring
over the reals into linear and conjugate-pair quadratic factors
therefore shows that both \(Q(z+Y)\) and \((-1)^mQ(-z-Y)\) have
strictly positive coefficients. We can test this as we go, because
the coefficient of \(Y^{m-k}\) depends only on the prefix through
\(c_k\). For the negative translation we replace \(c_i\) by
\((-1)^ic_i\). When \(P=B\), we have the additional information
that \(Q(2+Y)\) vanishes at \(\lambda+\lambda^{-1}-2>0\), so at
least one of its coefficients must be negative.

A known factor of \(B\) with a root larger than the proposed
\(\lambda\) immediately rules out \(B\). We can also test strict
dominance without a complete factorization. Remove cyclotomic factors
of orders 1 through 60 with multiplicity, leaving a quotient \(G\)
that still has root \(\lambda\). If its nonzero exponents have a
common divisor greater than one, rotation by a root of unity gives
another root of the same modulus. We may apply this test to \(B\)
itself as well, but always use the full \(B\) in the orbit tests.

\subsection{Bounds from singular orbits}\label{subsec:primitive}
The singular orbits give a lower bound for each new trace of
\(B\), so we can often shorten the progression before we know the
whole profile. Let \(2m=2g-2+s\) and \(W=4g-4-s=6g-6-2m\).
The \(s\) odd-pronged points account for at least \(s\) units of
order, leaving at most \(W\) for the even-pronged orbits.

If we provisionally fix the even part of the profile,
\eqref{eq:permutation} gives \(\widehat b_k\ge\widehat E_k\).
Knowing the previous counts, we can therefore start the progression at
\(E_k+\sum_{d\mid k,\,d<k}D_d\) and restrict it to the trace bounds.
Equivalently, at each prefix we can retain all possible even profiles
and intersect this set with those meeting the new bound. In genus
five we keep one bit per distinct vector of the first \(m\) primitive
contributions for total even order \(0,2,\ldots,W\).

Even without fixing any orbits, we can bound the negative terms in
the primitive counts. A negative term at \(k\) can arise only from
length \(k\) or, for even \(k\), length \(k/2\). It subtracts \(k\)
and costs at least \(2k\) or \(k\) units of order respectively.
Since each even orbit has at most one negative term, putting
\(\nu_k=1+(k\bmod 2)\) gives
\begin{equation}\label{eq:budget}
 \widehat b_k\ge -k\left\lfloor\frac W{k\nu_k}\right\rfloor,\qquad
 \sum_{k\ge1}\nu_k\max(0,-\widehat b_k)\le W .
\end{equation}
We use the first bound from genus six on. In genera eight and
nine we also apply the second inequality at every prefix before
specifying a profile. When \(0<W\le12\), we can narrow the list
further by keeping vectors from the following reduced even profiles.
\begin{itemize}
\item If \(p/d\) is even, omit the orbit for \(d=1\), and otherwise
replace \(p\) by \(2d\).
\item If \(p/d\) is odd, \(d\) is even. Omit the orbit for \(d=2\),
and otherwise replace \(p\) by \(d\).
\end{itemize}
Each operation weakly decreases both total order and every primitive
contribution, by the formula following \eqref{eq:base}. In the omitted
cases the contribution was nonnegative even at the coincident indices.
Nonzero terms occur only through \(2W\) since \(lp\le2l(p-2)\).
We therefore enumerate all reduced multisets up to order \(W\)
and, through \(\min(m,2W)\), discard a prefix only if no vector is
bounded above by its primitive counts. The program checks that all
vector entries are in \([-32,32]\), so clipping the test thresholds
to that interval cannot remove a possible vector. When we return to
the full profile test we use the original prong counts.

To match \(B\) with a profile, first require
\(\widehat b_k\ge\widehat V_k\). We can enumerate the entire even
part first and then add odd orbits in lexicographic order, allowing
repetitions. Each odd orbit costs \(lp\) at \(ld\), so a shortfall
at any stage will persist. All such indices are at most
\(\sum lp\le12g-12\). At completion we require the exact total order
and number \(s\) of odd-pronged points.

For each surviving pair of profile and \(B\), we test the possible
\(A\)'s using \eqref{eq:base}. In particular \(a_k-2-U_k\) must be
a sum of \(b_k-V_k\) signs, which tests both range and parity before
the full inversion.

\subsection{A moment test}\label{subsec:moment}
In the larger genera it helps to test several traces together,
because their individual bounds ignore the fact that they are sums
of powers of the same roots. For \(R>1\) and a real reciprocal
polynomial of degree \(2m\) with all roots of modulus less than
\(R\), put
\[
 M_0=m,\qquad M_k=\frac{t_k}{R^k+R^{-k}}\quad(k\ge1).
\]
Every Toeplitz matrix \((M_{|i-j|})_{0\le i,j\le k}\) is positive
semidefinite. Indeed, given real numbers \(a_0,\ldots,a_k\),
the function
\[
 \sum_{i,j=0}^k a_i a_j\,
 \frac{\operatorname{Re}(z^{|i-j|}+z^{-|i-j|})}
      {R^{|i-j|}+R^{-|i-j|}}
\]
is harmonic in the interior of \(R^{-1}\le |z|\le R\) and equals
\(\big|\sum_j a_j e^{ij\theta}\big|^2\) at angle \(\theta\) on both
boundary circles. By the minimum principle it is nonnegative
throughout the annulus. Summing over one representative of each
reciprocal pair gives the required quadratic form.

We use this test for \(B\) starting in genus seven and for the
compiled base search in genus nine. To work with integers, we
scale by \(10^7\) and, for \(k\ge1\), round the multiplier of
\(t_k\) down to the integer part of \(10^7/(R^k+R^{-k})\).
The error in that entry is at most
\(b'_k=\lfloor m(R^k+R^{-k})\rfloor\). Increasing the scaled diagonal
by \(2\sum_{k=1}^m b'_k\) makes the perturbation positive semidefinite
through index \(m\) by diagonal dominance.

Two test vectors suffice to give a useful restriction on the next
trace. At step \(k\), let \(T\) be the integer matrix through
index \(k\) and take a vector \(p\) of length \(k\) padded on the
right with zero. If \(q\) is its reversal, testing \(p\pm q\) gives
\[
       -H\le p^TTq\le H,\qquad H=p^TTp=q^TTq .
\]
Only the middle expression uses \(t_k\), with nonnegative slope
\(p_0^2\) times the rounded multiplier. We can therefore stop
increasing \(t_k\) at the first violation of the upper bound.
Starting with \((1024)\), at each later step we subtract a rounded
multiple of \(q\) from \(p\), keeping the leading 1024 and clamping
entries to magnitude 4096. The choice affects the strength of the
test, but any such vector gives a necessary condition.

\section{Auxiliary double covers}\label{sec:auxiliary}

A row can have the right numbers of periodic orbits on the
orientation cover and still fail to describe a surface map. When
\(s>0\), a second invariant character distinct from the foliation
character gives us two more double covers on which to test the row. The
same orbits must account for both new trace sequences, a particularly
strong restriction when one of the new homology groups has low
dimension.

\subsection{Choice of character}
To obtain the two new covers, we seek a nonzero invariant character
\(\chi\) distinct from the foliation character \(w\). We view a
double cover as a character on first homology with coefficients
in \(\F\), deleting the branch locus before taking homology.
The parity of \(A(1)\) determines how we choose the branch locus
\(E\) of \(\chi\).

If \(A(1)\) is even, \(I-f^*\) on \(H^1(S;\F)\) is singular, so we
can choose a nonzero fixed character there and take \(E=\varnothing\).
If \(A(1)\) is odd, we may use any invariant nonempty set
\(E\ne O\) of even cardinality. We use single even-length orbits
strictly contained in \(O\), and in genus three also a regular
reversing four-cycle when specified. Each choice gives a separate
necessary test.

To see why the second construction works, consider the characters
on \(S\setminus E\) taking value one on every peripheral loop.
They form a nonempty affine space over \(H^1(S;\F)\), since the
only relation on these loops in homology is that their sum is
zero and \(|E|\) is even. The induced affine map has linear part
\(f^*\), so invertibility of \(I-f^*\) gives a unique fixed point.

We construct the joint cover off \(E\cup O\) and complete it over
the punctures. Since the two nonzero characters \(\chi,w\) have
different branch sets, the joint cover is connected with deck
group \((\Z/2)^2\). Both characters are invariant, so \(f\) lifts
and its lifts commute with the deck group. Of the three nontrivial
double quotients defined by \(w,\chi,\chi+w\), the first is the
orientation cover. We choose a lift inducing \(F\) on this quotient.

\begin{lemma}\label{lem:newpolys}
The homology action on the joint cover has characteristic polynomial
\(ABCD\), where \(C,D\) are the anti-invariant polynomials for
\(\chi,\chi+w\). They are monic integral reciprocal polynomials of
degrees \(2g-2+|E|\) and \(2g-2+|E\mathbin{\triangle}O|\), respectively.
All their roots have modulus strictly less than \(\lambda\).
\end{lemma}

\begin{proof}
Over \(\Q\), split first homology into the simultaneous eigenspaces
of the two involutions. By transfer the invariant summand
identifies with base homology, and each other summand is the
anti-invariant homology of its double quotient. The branch sets for
the last two quotients are \(E\) and \(E\mathbin{\triangle}O\).
Riemann--Hurwitz and the intersection pairing give the assertions on
degrees and reciprocity as in Lemma~\ref{lem:homology}.

Branching doubles the prong count, so even a marked regular point
gives a four-prong upstairs if it is a branch point. The lift on
the joint cover is pseudo-Anosov with the original stretch factor
and preserves the orientations of the pulled-back foliations.
By \cite[Lemma~4.3(b)]{BB} the eigenvalue \(\lambda\) is simple
and strictly dominant. Since it already occurs in \(B\), all roots
of \(C,D\) have strictly smaller modulus.
\end{proof}

\subsection{The signed contributions}
We can now compute the traces \(c_k=t_k(C)\) and \(d_k=t_k(D)\)
orbit by orbit, keeping track of which returns exchange the sheets.
For a double quotient, the anti-invariant trace is the base
Lefschetz number minus the Lefschetz number of the lift. Over an
unbranched orbit of length \(l\), write \(\varepsilon=1\) if the first
return preserves both sheets and \(\varepsilon=-1\) if it exchanges
them. At \(k=lq\) each fixed point has either two fixed lifts or
none, so the trace contribution is minus the base index sum times
\(\varepsilon^q\).

For a singular orbit with contributions \(s^+,s^-\) as in
\eqref{eq:indices}, substitution in that table gives the downstairs
index sum \((s^++s^-)/2\). Put
\[
           (u,v)=\left(-\frac{s^++s^-}{2},\frac{s^--s^+}{2}\right).
\]
As before, an orbit contributes only at multiples \(k=lq\) of its
length. Which sheet sign we use for \((c_k,d_k)\) depends on where
the two covers branch.

\begin{enumerate}
\item Off \(E\), the sheet sign of \(\chi\) gives the contribution
\(\varepsilon^q(u,v)\), because locally the lift for \(\chi+w\)
agrees with the foliation lift up to this sheet sign. Composing with
the deck involution interchanges the two local index sums for the
foliation cover, negating their half-difference. This applies also at
an odd-pronged branch point, since a local trivialization of the
unbranched cover identifies the two branched covers there.
\item On a singular orbit in \(E\) the prong count is odd, so the
\(\chi+w\) cover is locally unbranched. Using its sheet sign in the
same argument interchanges the roles of the covers and gives
\(\varepsilon^q(v,u)\).
\item If \(E\) is a regular reversing four-cycle, both new covers
branch there. For odd \(q\) the indices downstairs and upstairs
are both one, while for even \(q\) the downstairs index is \(-1\).
Since the first-return rotation on the four prongs upstairs is
odd modulo four, the upstairs index is \(1\) for \(q\equiv2\pmod4\)
and \(-3\) for \(4\mid q\).
The four points together contribute \(8(-1)^{q/2}\) to each trace
for even \(q\), and zero for odd \(q\).
\end{enumerate}

After removing the marked regular orbit, if any, from \(P_l,N_l\),
we need only the sums of the \(\chi\)-sheet signs among the remaining
regular orbits of length \(l\). Denote these sums by \(p_l,n_l\)
for preserving and reversing returns respectively, so that
\begin{equation}\label{eq:signs}
   p_l\in\{-P_l,-P_l+2,\ldots,P_l\},\qquad
   n_l\in\{-N_l,-N_l+2,\ldots,N_l\}.
\end{equation}
By the regular indices, the contribution to \((c_k,d_k)\) is
\begin{equation}\label{eq:twisted}
 \begin{cases}
  l(p_l-n_l,\,p_l+n_l)&q\text{ odd},\\
  l(P_l+N_l,\,P_l+N_l)&q\text{ even}.
 \end{cases}
\end{equation}
In particular the even powers remember the numbers of orbits and
are independent of the sheet signs.

\subsection{Forcing the later signs}
Reciprocity limits the number of periods at which we need to try
signs independently. Let \(m=\max(\deg C,\deg D)/2\). For each choice
of signs on the singular orbits and sums in \eqref{eq:signs} for
\(l\leq m\), we obtain the traces through \(m\). We then recover
\(C,D\) by \eqref{eq:newton} and reciprocity, requiring integral
coefficients and agreement with all the traces used, including those
beyond half the smaller degree.

For any known factor \(G\) of \(B\) having root \(\lambda\),
discard the choice when \(G\) divides any of
\(C(X),C(-X),D(X),D(-X)\). Divisibility would force one of
\(\lambda,-\lambda\) as a root, contrary to Lemma~\ref{lem:newpolys}.
This test needs no irreducibility hypothesis on \(G\).

For each later period through the chosen cutoff we calculate
\(c_k,d_k\) from the polynomials, then subtract the singular and
marked contributions and the regular contributions from proper
divisors. If the residuals are \(x,y\), \eqref{eq:twisted} forces
\[
                  p_k=\frac{x+y}{2k},\qquad
                  n_k=\frac{y-x}{2k}.
\]
It remains to check \eqref{eq:signs} before proceeding to the next
period. Allowing independent signs includes every actual lift even
if some of the choices cannot arise simultaneously.

When the degrees differ, we can save work by enumerating only
through half the smaller degree at first. Beyond that point, the
traces of the smaller polynomial fix one of \(p_k-n_k,p_k+n_k\)
after subtraction of earlier returns. Thus one sum determines the
other while we complete the larger polynomial, so the two procedures
test the same possibilities.

In genera seven through nine test the unbranched character for
even \(A(1)\). For odd \(A(1)\) test every even-length orbit
properly contained in \(O\), retaining the row if there is no
such orbit. In both cases take \(G\) to be the quotient of \(B\)
after cyclotomic division and use the regular-orbit cutoff in
Table~\ref{tab:parameters}.

\section{Real edges and peripheral circuits}\label{sec:track}

We now use the homology polynomials to constrain paths on the
surface. A train track replaces each edge image by a word, and
the two polynomials tell us how many closed walks those words must
produce, with each sign. The order of the letters must also respect
the local geometry at the switches.

Puncture at all singularities and, where indicated, mark a regular
orbit as well. We use the construction only when the punctures
split into two nonempty invariant sets \(X_I,X_O\), called the inner
and outer punctures. We recall the features we need from the
standardly embedded Markov track of Hironaka and Tsang
\cite[Definitions~2.7 and 3.1, Constructions~3.6, 3.8, 3.9]{HT}.
\subsection{The graph and its words}
The distinction between two kinds of edge lets us read off which
letters can follow one another. Around each inner \(p\)-pronged
puncture the track has an infinitesimal \(p\)-gon whose switches
correspond to the sides of the stable star. All other edges are
\emph{real}. At each switch the two infinitesimal half-edges lie
on one side and a nonempty consecutive block of real half-edges
lies on the other (Figure~\ref{fig:track}).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  font=\small, line cap=round,
  real/.style={draw=trackred,line width=1.05pt},
  pointer/.style={-{Stealth[length=1.65mm,width=1.25mm]},line width=.43pt,black!75}]
\coordinate (R) at (2.25,0);
\coordinate (T) at (0,1.41);
\coordinate (L) at (-2.25,0);
\coordinate (B) at (0,-1.41);
% The two infinitesimal germs at each switch are tangent on the same side.
\draw[inkblue,line width=1.65pt,fill=inkblue!7]
  (R) .. controls (.73,0) and (0,.42) .. (T)
      .. controls (0,.42) and (-.73,0) .. (L)
      .. controls (-.73,0) and (0,-.42) .. (B)
      .. controls (0,-.42) and (.73,0) .. (R);
\draw[real] (T) .. controls (0,1.95) and (-.12,2.14) .. (-.36,2.43);
\draw[real] (B) .. controls (0,-1.95) and (-.12,-2.14) .. (-.36,-2.43);
\draw[real] (L) .. controls (-3.72,0) and (-4.12,-.19) .. (-5.85,-.54);
\fill[trackred!8] (R) .. controls (3.97,0) and (4.39,1.40) .. (5.83,1.40)
  -- (5.83,-1.40) .. controls (4.39,-1.40) and (3.97,0) .. (R);
\foreach \s in {-1,1}{
  \draw[real] (R) .. controls (3.97,0) and (4.39,\s*1.40) .. (5.83,\s*1.40);
}
\foreach \v/\pos/\idx in {R/above/1,T/right/2,L/above/3,B/right/4}{
  \fill (\v) circle[radius=1.9pt] node[\pos=2pt] {\(v_{\idx}\)};
}
\draw[fill=white,line width=.8pt] (0,0) circle[radius=2.3pt];
\draw[pointer] (-2.98,1.72) node[left] {infinitesimal edge}
  -- (-1.68,1.72) -- (-.56,.52);
\draw[pointer] (-3.97,-1.60) node[left] {switch}
  -- (-3.2,-1.60) -- (-2.33,-.12);
\draw[pointer] (1.69,-2.02) node[right] {inner puncture}
  -- (1.17,-2.02) -- (.08,-.14);
\draw[pointer] (4.14,0) node[right] {outer cusp} -- (2.71,0);
\node[trackred,above] at (5.02,1.49) {real edge};
\node[trackred,below] at (5.02,-1.49) {real edge};
\end{tikzpicture}
\caption{A standardly embedded track near a four-pronged inner
puncture. Follow the thick infinitesimal edges around the puncture
through the four switches. At \(v_1\) two real edges leave on the
other side of the switch, forming a cusp of an outer boundary between them.}
\label{fig:track}
\end{figure}

The track is a spine of the punctured surface, and its map represents
the surface map up to homotopy. Since there are as many infinitesimal
edges as switches, the number of real edges is minus the Euler
characteristic of the punctured surface. The outer boundary components
of the tie neighborhood correspond to the outer punctures, with the
number of cusps equal to the prong count
\cite[Propositions~3.2, 3.7, 3.10 and Remark~3.11]{HT}.

Choose an orientation for each real edge and record the real
traversals in its image as a word of signed letters. If \(\bar a\)
denotes the reverse of a letter \(a\), then the image of \(\bar a\)
is the reversed word with every sign changed. Denote the matrix of
unsigned occurrence counts by \(M\), and the matrix of signed counts
by \(C_{\rm e}\), in each case indexing the rows by source edges.
By \cite[Propositions~3.12 and 3.13]{HT}, \(M\) is primitive with
spectral radius \(\lambda\).

The first letter of an image will let us follow individual
directions through the switches. Write \(D(a)\) for the first
letter of the image of \(a\). The track map permutes infinitesimal
directions, so its derivative must take real directions to real
directions to preserve the separation at the switches. Each real edge
image therefore starts and ends with real traversals, alternating
with infinitesimal traversals. In particular the initial switch of
\(D(a)\) is the image of the initial switch of \(a\). In our
applications the infinitesimal polygons have at least three sides,
so the single infinitesimal edge between successive real letters
joins distinct switches. This rules out adjacent inverse letters.

\subsection{Two traces on real edges}\label{subsec:chains}
To compute the traces of \(C_{\rm e}\) and \(M\) from \(A\) and
\(B\), we have to account for the homology classes introduced by
puncturing. Write \(\chi_J(X)=\det(XI-J)\) for a square matrix \(J\).
The calculation also applies to marked regular periodic points,
which we treat as two-pronged punctures
\cite[Definitions~2.1 and 2.2]{HT}. Their return order is 1 or 2
according as they preserve or reverse the local orientation.

\begin{lemma}\label{lem:chains}
Let \(N=2g-2+\sum l\) be the number of real edges, with the sum
over all puncture orbits. Then
\[
 \chi_{C_{\rm e}}(X)=A(X)\frac{\prod (X^l-1)}{(X-1)^2},
 \qquad
 \chi_M(X)=B(X)\prod_{p\ \mathrm{even}}(X^l-(-1)^{p/d}).
\]
In particular, when all prong counts are odd, \(\chi_M=B\).
\end{lemma}
\begin{proof}
Orient each infinitesimal polygon coherently, so that sending an
infinitesimal edge to its initial vertex identifies the permutation
on infinitesimal edge chains with that on vertex chains. These two
actions therefore cancel in the chain calculation. On the quotient
of edge chains by infinitesimal chains the action is \(C_{\rm e}\)
up to transpose, and the exact sequences of a connected graph give
its characteristic polynomial as the one on first homology divided
by \(X-1\). On first homology of the punctured surface the peripheral
classes contribute \(\prod(X^l-1)/(X-1)\) because their sum is
the only relation. Filling the punctures gives the remaining
factor \(A\).

For the unsigned action, lift the rectangles and track to the
orientation cover using the preferred lift \(F\). The construction
is natural under this lift
\cite[following Construction~3.6 and Proposition~3.10]{HT},
and lifting the embedding makes the identification with surface
homology respect the deck action. The same cancellation applies to
anti-invariant chains, where zeroth homology contributes nothing.

Orient the lifted real edges along the oriented unstable direction
of their rectangles, so that all image traversals upstairs have
positive sign. Since the involution takes each oriented lift to the
negative of its partner, the sums of paired lifts form a basis on
the anti-invariant real chains. The action in that basis is the
unsigned matrix up to transpose.

An odd puncture has a single lift, while an even one has two and
thus supplies an anti-invariant generator given by the difference
of their peripheral classes. The sole peripheral relation is invariant.
By the alternating choices of orientation, first return on a
difference has sign \((-1)^{p/d}\), which gives the extra factors
in \(\chi_M\). Filling again leaves the homology action, this time
with polynomial \(B\).
\end{proof}

We can now read the traces as walk counts in a directed multigraph
whose vertices are the real edges. Each occurrence of \(j\) in the
image of \(i\) gives one arc \(i\to j\) with the sign of that
traversal, so parallel occurrences are distinguished. The graph
is strongly connected by primitivity of \(M\). If \(T_k^\pm\)
counts rooted closed walks of length \(k\) with the indicated sign,
the two traces give
\[
 T_k^\pm=\tfrac12\big(\tr M^k\pm\tr C_{\rm e}^k\big).
\]
The product of arc signs on a path records the orientation change
between its ends.

\subsection{Cycles that have to meet}
We can sometimes exclude a graph before constructing it, because
a simple cycle missing a vertex must meet another cycle and their
concatenations must appear in the walk counts. Write \(b_{k,t}\) for the number
of primitive cyclic walks of length \(k\) and sign \((-1)^t\), up
to cyclic shift. Here a walk is primitive if its arc word is not
a proper power. A primitive walk of length \(d\) and each of its
repetitions have exactly \(d\) distinct choices of root, so
\begin{equation}\label{eq:walks}
 \tr M^k=\sum_{d\mid k}d(b_{d,0}+b_{d,1}),\qquad
 T_k^-=\sum_{\substack{d\mid k\\ k/d\ \mathrm{odd}}}d\,b_{d,1}.
\end{equation}
These equations determine the counts successively.

\begin{lemma}\label{lem:meet}
Let \(h\) be the girth. If \(d<\min(2h,N)\) and \(b_{d,t}>0\),
there must be a second cycle of length \(e\le N\) and sign
\((-1)^u\), requiring a second copy if \((e,u)=(d,t)\), such that
\[
 b_{id+je,\,(it+ju)\bmod 2}>0\qquad(i,j\ge1).
\]
\end{lemma}
\begin{proof}
A walk \(C\) counted at \(d\) is simple, since any internal repetition
splits it into two walks of lengths at least \(h\). As \(d<N\),
strong connectivity gives an arc leaving the vertex set of \(C\).
Together with a shortest path back to its source, this arc gives
a different simple cycle \(E\). Each cycle contains an arc absent
from the other. To prove that \(C^iE^j\), based at the common
vertex, is primitive, erase everything except those two arcs.
The resulting cyclic word \(a^ib^j\) has only one transition
from \(a\) to \(b\). As erasure preserves repetition, the original
walk must be primitive as well.
\end{proof}
The short-cycle test tries every length and sign for the second
cycle, checking \eqref{eq:walks} through \(4N\).

\subsection{Directions and turns}\label{subsec:turns}
The walk counts constrain the order of the letters because the first
and last letters of each image determine the images of both directions
of its edge. In particular, the initial switch of \(D(a)\) is the
successor of the initial switch of \(a\). The nonempty finite set
of directions based at a switch orbit of length \(L\) thus maps to
itself, so it supports at least one cycle of \(D\) of length divisible
by \(L\). There are \(2N\) directions in all, so when
\(2N-\sum L<\min L\), there is exactly one cycle of length \(L\)
over each orbit. Numbering the switches in each orbit in iteration
order, we obtain the following rule for their labels.
\[
                      s(D(a))=s(a)+1\pmod L.
\]
Once a shift on a cycle is chosen, we label every direction feeding
into it by following \(D\) forward and subtracting the number of steps.

These labels allow us to test a turn between consecutive letters
\(a,b\) of an image. The intervening infinitesimal edge must join
\(s(\bar a)\) and \(s(b)\), so the two switches must be adjacent
in the same polygon.
On a transitive orbit of \(m\) triangles this means a difference
\(\pm m\bmod 3m\). On an orbit of \(m\) polygons with \(p\) sides
and transitive prong rotation it means \(\pm mr\bmod mp\) for a
single unit \(r\bmod p\) common to all these turns. Indeed the
first return is a rotation through a unit number of sides, so
the inverse of that step gives the number of returns needed to
reach a neighbor. We allow all possible units up to sign.

A second restriction comes from following \(D\) until we see
the opposite direction of the same edge. When the trace allows only
one negative walk up to rotation at the resulting length, the
positions of all such pairs are tightly constrained.

\begin{lemma}[Consecutive pairs]\label{lem:block}
Consider one length-\(L\) cycle of \(D\), with directions \(a_i\)
in cyclic order. A pair \(a_i=\bar a_{i+d}\) with \(0<d<L/2\)
requires \(T_d^-\ge d\). If \(T_d^-=d\), its possible starts on this
cycle form a single consecutive block of length at most \(d\)
when nonempty. Every start except the last in the block forces a
one-letter image.
\end{lemma}
\begin{proof}
Following first letters from \(i\) to \(i+d\) gives a negative
closed walk on underlying edges. Since both directions of the
starting edge are used at the ends, its vertex occurs only once
before the endpoint. The walk therefore has \(d\) distinct rotations.
Under equality these account for all negative walks of length \(d\),
so the walks from all such pairs agree up to rotation, including
the arc occurrences.

For different starts \(i,j\), the vertex at \(j\) occurs on the walk
from \(i\), and its only positions on the cycle are \(j,j+d\).
After exchanging starts if needed we get \(j=i+r\) with \(0<r<d\).
The two traversals align at that vertex, which occurs only once on
the walk. Their common cyclic word implies that the vertices at
\(i+t\) and \(i+d+t\) agree for \(0\le t\le r\). The directions
there are distinct and hence paired, so the shorter interval between
any two starts consists of starts. This gives one block of length
at most \(d\), since \(d+1\) starts would use one position twice.

At adjacent starts \(i,i+1\) the image of \(a_i\) begins and ends
with \(a_{i+1}\). If these were distinct occurrences, replacing the
first by the last would give a second rooted negative walk at the
initial vertex. This contradicts uniqueness and the single visit.
\end{proof}

\subsection{Completing a prescribed cycle of directions}\label{subsec:completion}
A single long cycle of \(D\) already prescribes many of the first
and last letters. We explain how to complete the remaining edge
images without missing a possible ordering. The individual cases
will specify the changes for two cycles.

First enumerate all permitted placements of pairs with distinct
endpoints, up to simultaneous cyclic shift. Identify the paired
positions to obtain the vertices of the projected cycle, which we
call the old vertices. Orient each corresponding edge by its first
occurrence. Projecting the cycle to a signed graph now prescribes
the first occurrence in each reading. If both readings use the
same signed arc in the forward row, check the singleton condition
of Lemma~\ref{lem:block}, or its variant below. When two occurrences
are required we count them separately.

To see where the missing vertices can occur, suppose \(N\) is even
and \(\det M=1\). A positive term in the permutation expansion gives
a covering permutation with an even number of cycles. In our
applications \(4h>N\), so there are exactly two. If fewer than
\(h\) vertices are missing from the projection, both cycles meet
it, and we can cut them at the old vertices into paths with new
interiors. These paths have distinct old sources and distinct old
destinations.

For each old source, try using an existing occurrence to an unused
destination or inserting a path. If a single step is already present,
we may select that occurrence and add extra copies later. Number the
new vertices in order of appearance and orient their edges so that
the entering arcs are positive, trying both signs for the final arc.
Whenever a cycle closes, we require positive unsigned trace both at
its length and at the complementary length. The partial graph stays
strongly connected throughout.

We can reject a partial graph as soon as the number of rooted
walks of either sign exceeds the target, since adding arcs can
only increase these counts. Inserting a path of length \(r\) from
\(i\) to \(j\) adds at least \(k\) rooted walks of length \(k\)
for each old return path of length \(k-r\), with sign the product
of the path signs. One specified new occurrence appears exactly
once, in any of \(k\) positions. Thus these walks are distinct and
primitive, so the same test can use primitive deficits in rooted
units \(k b_{k,t}\).

After completing the permutation we add further signed arcs singly.
Choose a length and sign for which the count is deficient. At least
one new occurrence must belong to a missing walk of this type, so
we test each possible new arc for membership in such a walk by
checking reachability with the prescribed length and sign, allowing
all currently permitted arcs together. Order the resulting list and
branch on the first additional arc used from it, omitting earlier
options but allowing further copies of the chosen arc. This covers
every completing multiset. Each new arc closes a walk of length at
most \(N\) with an old simple return path, so the procedure terminates
and no further arc can be added once all counts through \(N\) agree.

We can also eliminate impossible turns before completing a graph.
Enlarge each row by every permitted optional letter, then propagate
possible initial-switch labels backwards from the known cycles through
these enlarged rows, subtracting one per step. At most as many steps
are needed as there are directions outside the cycles. The resulting
sets contain all true labels, so in either reading of a row with
prescribed first letter we allow every turn possible for some labels
in these sets. If a mandatory letter is unreachable from the first,
we reject the row. If an optional letter is unreachable, we may
remove it.

For a completed graph, try all first and last occurrences respecting
the prescribed cycles, using distinct occurrences for words of length
greater than one. This determines \(D\), so we can test its cycles
and recover the labels. Viewing each letter as an edge between
polygons, we require the total outgoing minus incoming incidence
of a row to equal the initial vertex minus the terminal vertex of
the word. Finally we try all distinct orders of interior letters
satisfying the turn test. Once endpoints and labels are fixed, this
can be done independently by row, provided a single choice of polygon
steps works throughout.

\section{Genus three}\label{sec:small}

In genus three the two cover tests leave just two rows, and we
exclude both by following loops around punctures. We begin with the
two smallest degrees of \(B\), where direct estimates suffice.

Write \(T=K_3\) and \(\alpha=\beta_3\), and assume
\(1<\lambda<\alpha\). Here \(s\) is one of \(0,2,4,6,8\).
For the trace estimates set
\[
 R=\frac{701}{500},\qquad U=R+R^{-1}=\frac{741401}{350500}.
\]
The substitution \(Y=X+X^{-1}\) gives
\(T(X)=X^3(Y^3-4Y-1)\). Since the cubic increases on \([2,\infty)\)
and changes sign from negative at 2 to positive at \(U\), we have
\(\alpha<R\).

\begin{proposition}\label{prop:small}
The cases \(s=0\) and \(s=2\) cannot occur.
\end{proposition}

\subsection{The unbranched case}
When \(s=0\), reciprocity reduces \(B\) to a quadratic whose
integrality rules out a root in the required interval. Indeed,
write \(B(X)=X^2 H(X+X^{-1})\) with \(H\) a monic integral quadratic.
One root is \(t=\lambda+\lambda^{-1}\in(2,U)\), so the other root
\(v\) is real and satisfies \(-t<v<t\) by strict dominance. Hence
\[
 |H(2)|=|(2-t)(2-v)|<(U-2)(U+2)<1 .
\]
Since \(H(2)\) is an integer and \(t>2\), we must have \(v=2\).
The sum of the roots would then make \(t\) an integer, contrary to
\(2<t<U<17/8\).

\subsection{A weighted trace bound}
When \(s=2\), we need an additional inequality to restrict the
possible sextics \(B\). Even-pronged singularities can make negative
contributions to \(b_k\), but their total order is at most six.
Combining three traces lets us use this bound without specifying
how the singularities are permuted.

\begin{lemma}\label{lem:weighted}
If \(s=2\), then \(5b_1-b_2+2b_4\geq-9\).
\end{lemma}
\begin{proof}
By \eqref{eq:permutation}, the differences \(b_k-E_k\) at
\(k=1,2,4\) are nonnegative and nondecreasing, so their contribution
to the asserted combination is nonnegative.

For a single even-pronged orbit let \(e_k\) be its contribution
to \(E_k\). By \eqref{eq:indices}, it is zero unless \(l\mid k\).
Otherwise it is \(l(p-1)\) if \(p\mid j\), \(l\) if \(j\) is odd,
and \(-l\) in the remaining case. The possible pairs \((l,p)\)
satisfy \(l(p-2)\leq6\). Substituting \(0\leq r<p\) gives
\[
\begin{array}{c|rrrrr}
 (l,p)&(1,4)&(2,4)&(3,4)&(1,6)&(1,8)\\ \hline
 \min_r (5e_1-e_2+2e_4)&-2&-6&0&-6&2 .
\end{array}
\]
Each entry is at least \(-3l(p-2)/2\), so summing over the even
orbits proves the lemma.
\end{proof}

\subsection{The reciprocal sextic}
Combining the weighted inequality with the root and trace bounds
leaves two integral sextics to check. We will exclude one by strict
dominance and the other by the assumption \(\lambda<\alpha\). For \(B=[a,b,c]\) we have
\[
 B(X)=X^3H(X+X^{-1}),\qquad
 H(Y)=Y^3+aY^2+(b-3)Y+c-2a.
\]
By the reciprocal pair estimate every root of \(H\) has modulus
less than \(U\), and one of them is \(t=\lambda+\lambda^{-1}\in(2,U)\).

The key restriction on the coefficients is \(H(2)=-1\).
If 2 were a root, dividing out all
factors \(Y-2\) would give a monic integral polynomial of degree at
most two with root \(t\). At 2 its absolute value would be a nonzero
integer less than \((U-2)(U+2)<1\). A second real root above 2
would likewise give \(0<|H(2)|<(U-2)^2(U+2)<1\).
Thus \(H(2)<0\), and \(|H(2)|<(U-2)(U+2)^2<2\), as claimed.

The first four bounds in \eqref{eq:tracebound} are \(6,7,9,12\).
For each of the \(13\cdot15\) pairs \((a,b_2)\) with
\(|a|\leq6,\ |b_2|\leq7\), compute
\[
\begin{aligned}
 b&=(a^2-b_2)/2, & c&=-3-2a-2b,\\
 b_3&=-ab_2+ab-3c, & b_4&=-ab_3-bb_2+ac-4b.
\end{aligned}
\]
These are Newton's identities with \(b_1=-a\) and \(H(2)=-1\).
We require \(b\in\Z\), the bounds on \(b_3,b_4\), the inequality
of Lemma~\ref{lem:weighted}, and the necessary sign
\[
   512 H(17/8)=-512+64(9+4a+b)+8(6+a)+1>0 .
\]
Only \((0,0,-3)\) and \((0,-1,-1)\) remain. The first gives
\(B=X^6-3X^3+1\), whose roots occur in triples of equal modulus,
contrary to strict dominance. The second gives \(B=T\), contrary
to \(\lambda<\alpha\). Together with the unbranched case this
proves Proposition~\ref{prop:small}.

\subsection{Seven possible stretch factors}\label{sec:enumeration}
We now apply the orbit equations to the remaining cases \(s=4,6\)
or \(8\), where \(B\) has degree \(8,10,12\) respectively. The
resulting list provides the input for the auxiliary covers.

\begin{proposition}\label{prop:seventeen}
The singular orbits and polynomials \(A,B\) must occur in
Table~\ref{tab:models}. Every singular first return permutes its
prongs transitively. The possible stretch factors are the seven
numbers in Table~\ref{tab:roots}.
\end{proposition}

In the search of Section~\ref{sec:finite} we use the whole signed
trace range for \(A\), but we can shorten it considerably for \(B\).
First fix the orbit data of the even singularities, hence \(E_k\).
Once the previous exact-period counts \(D_d\) in
\eqref{eq:permutation} are known, we start at
\[
             E_k+\sum_{d\mid k,\ d<k}D_d
\]
and add nonnegative multiples of \(k\) within the trace bounds.
We take the union over the even-singularity data, which in degree
twelve reduces to a single choice because all eight singularities
are three-pronged and \(E_k=0\).

For every completed polynomial \(J\), we continue the Newton
recurrence through \(k=48\), testing \eqref{eq:tracebound}. Every
coefficient of \(J(R+X)\) must be positive, since each real linear
factor becomes \(X+R-z\) with \(z<R\), while a nonreal conjugate
pair gives
\[
        X^2+2(R-\operatorname{Re}z)X+|R-z|^2 .
\]
For \(B\) we impose two further tests. Since \(B(1+X)\) vanishes
at \(\lambda-1>0\), some coefficient must be negative. Also, the
greatest common divisor of the exponents with nonzero coefficient
in \(B\) must be one, since otherwise multiplication by a nontrivial
root of unity would carry \(\lambda\) to another root of equal modulus.

For each profile generated as in Section~\ref{sec:orientation}
and each pair \(A,B\), we apply \eqref{eq:regular} through \(k=24\).
The trace bound and the regular-orbit test are necessary at every
period, so either truncation can only enlarge the list. We obtain
170 combinations with 48 distinct polynomials \(B\).

\subsection{The factors}
To identify the possible stretch factors it suffices to isolate the
factors of \(B\) that could contain a strictly dominant root between
one and \(\alpha\). Of the 48 polynomials, 25 are divisible by \(T\),
which would give a root larger than \(\lambda\). Another 14 have one
of the factors
\[
 X^6-3X^3+1,\quad X^8-4X^4+1,\quad
 X^{10}-X^8-X^6-X^4-X^2+1
\]
with a cofactor having nonnegative coefficients after translation
by one. Since the cofactor is positive above one, \(\lambda\) would
have to occur in the displayed factor, whose rotationally symmetric
root set contradicts strict dominance.

For each of the remaining nine polynomials, exact division gives a
factor of the form
\begin{equation}\label{eq:factor}
    F(X)=X^m\big(u H(u)-c\big),\qquad
    u=X+X^{-1}-2=\frac{(X-1)^2}{X},\qquad m=1+\deg H ,
\end{equation}
again with cofactor positive above one. Table~\ref{tab:roots} lists
the seven distinct possibilities. As \(X\) increases from one to
infinity, \(u\) increases strictly from zero to infinity. Since \(H\)
has nonnegative coefficients and is nonzero, \(u H(u)=c\) has
exactly one solution there. Rational substitution gives opposite
signs at the two endpoints specified by \(n\), and
Table~\ref{tab:models} gives the complete list after these divisions.
This proves Proposition~\ref{prop:seventeen}.

\begin{table}[htbp]
\caption{The seven factors in \eqref{eq:factor}. The root lies in
\((n/10^6,(n+1)/10^6)\). The last column lists the coefficients of
\(H\) in ascending order.}\label{tab:roots}
\centering
\renewcommand{\arraystretch}{1.08}
\begin{tabular}{crcl}
\toprule
Factor & \(n\)& \(c\)& Coefficients of \(H\)\\
\midrule
\(F_1\) & 1306691 & 2 & \((24,50,35,10,1)\)\\
\(F_2\) & 1324717 & 1 & \((12,7,1)\)\\
\(F_3\) & 1343719 & 1 & \((10,15,7,1)\)\\
\(F_4\) & 1348524 & 4 & \((34,105,112,54,12,1)\)\\
\(F_5\) & 1363878 & 2 & \((16,44,34,10,1)\)\\
\(F_6\) & 1389627 & 1 & \((0,72,102,53,12,1)\)\\
\(F_7\) & 1391000 & 2 & \((14,35,28,9,1)\)\\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[htbp]
\caption{The seventeen rows. A pair \((l,p)\) denotes an orbit of
length \(l\) with \(p\) prongs. The last two columns use the reciprocal
coefficient convention of Section~\ref{sec:finite}.}\label{tab:models}
\centering
\small
\renewcommand{\arraystretch}{1.08}
\setlength{\tabcolsep}{5pt}
\begin{tabular}{rclll}
\toprule
Row & Factor & Singular orbits & \(A\) & \(B\)\\
\midrule
1 & \(F_1\) & \((2,3)\,(6,3)\) & \([-4,7,-8]\) & \([-2,1,0,-1,0,2]\)\\
2 & \(F_1\) & \((2,3)\,(6,3)\) & \([-2,1,0]\) & \([-2,1,0,-1,0,2]\)\\
3 & \(F_1\) & \((2,3)\,(6,3)\) & \([0,-1,0]\) & \([-2,1,0,-1,0,2]\)\\
4 & \(F_1\) & \((8,3)\) & \([-2,0,2]\) & \([-2,1,0,-1,0,2]\)\\
5 & \(F_1\) & \((2,3)\,(3,3)\,(1,5)\) & \([-1,1,0]\) & \([0,0,0,-1,-2]\)\\
6 & \(F_2\) & \((1,3)\,(7,3)\) & \([-3,3,-2]\) & \([-2,1,-1,2,-3,4]\)\\
7 & \(F_2\) & \((1,3)\,(7,3)\) & \([1,-1,-2]\) & \([-2,1,-1,2,-3,4]\)\\
8 & \(F_3\) & \((3,3)\,(1,4)\,(1,5)\) & \([0,0,1]\) & \([-1,1,-1,-1]\)\\
9 & \(F_4\) & \((2,3)\,(6,3)\) & \([-2,2,-2]\) & \([0,0,0,0,-2,-2]\)\\
10 & \(F_5\) & \((4,3)\,(4,3)\) & \([-2,1,0]\) & \([-2,0,2,-1,-2,4]\)\\
11 & \(F_5\) & \((4,3)\,(4,3)\) & \([-2,1,0]\) & \([0,0,0,-1,-2,0]\)\\
12 & \(F_5\) & \((8,3)\) & \([-4,7,-8]\) & \([-2,0,2,-1,-2,4]\)\\
13 & \(F_5\) & \((8,3)\) & \([-2,-1,4]\) & \([-2,0,2,-1,-2,4]\)\\
14 & \(F_5\) & \((8,3)\) & \([-2,1,0]\) & \([0,0,0,-1,-2,0]\)\\
15 & \(F_5\) & \((8,3)\) & \([0,-1,0]\) & \([-2,0,2,-1,-2,4]\)\\
16 & \(F_6\) & \((1,3)\,(7,3)\) & \([-1,1,-1]\) & \([0,-1,-2,-1,2,1]\)\\
17 & \(F_7\) & \((2,3)\,(4,3)\,(1,4)\) & \([-1,1,-1]\) & \([-1,1,-1,0,-2]\)\\
\bottomrule
\end{tabular}
\end{table}

\subsection{The auxiliary test in genus three}
Before constructing any tracks, we can eliminate fifteen of the
seventeen rows by asking whether their orbits admit the
required sheet signs.
\begin{proposition}\label{prop:two}
Only rows 8 and 9 of Table~\ref{tab:models} satisfy the auxiliary
cover constraints. The corresponding polynomials \(B\) are
\begin{align*}
 P(X)&=\octicP,\\
 Q(X)&=\twelfthQ .
\end{align*}
\end{proposition}

We apply Section~\ref{sec:auxiliary} through period 24, using \(F_i\)
in Table~\ref{tab:roots} for the divisibility test. When \(A(1)\) is
odd, we take \(E\) to be the unique orbit of length four. Only rows
8, 16 and 17 require this choice. In rows 8 and 16,
\eqref{eq:regular} gives one regular reversing orbit and no other
orbit of period four, while in row 17 there is just the singular
orbit of length four. Thus \(E\) is defined and differs from \(O\)
in all three cases. The enumeration leaves exactly rows 8 and 9,
proving Proposition~\ref{prop:two}.

\begin{example}\label{ex:signs}
Consider row 5. Here \(A(1)=2\). Through period six, the regular
orbits consist of one reversing orbit of length four and one of length
five. Write \(a,b\in\{1,-1\}\) for the sheet signs of the fixed
five-prong and the two-cycle of three-prongs, and \(e\) for that of
the regular four-cycle. Then \(c_1=-a,\ c_2=-1-2b\), so
\(C=[a,1+b]\). Its fourth Newton sum is 1 for both values of \(b\).
The orbit contributions give \(c_4=-3-4e\), whence \(e=-1\).
Now \(D\) has degree ten and
\(d_1=d_2=d_3=0,\ d_4=4e=-4\). By reciprocity its coefficients at
\(X^6\) and \(X^4\) are both 1, so \(d_6=-6\). The only contribution
to \(d_6\) comes from the two-cycle and equals \(6b\), forcing
\(b=-1\). But then \(C=[a,0]\) has sixth Newton sum 4, whereas
the three singular orbits give \(c_6=-1+4b-3=-8\).
\end{example}

\subsection{Peripheral circuits}\label{sec:exclusion}
To distinguish the last two rows from surface maps, we use the
fact that the image words must permute the peripheral conjugacy
classes. In both cases the infinitesimal polygons have at least
three sides, which lets us read the peripheral circuits directly
from the real edges.

Fill the inner punctures and contract each disk bounded by an
infinitesimal polygon to a vertex. The resulting graph \(G\) is a
spine of the surface with just the outer punctures. Since the track
map permutes the polygons, it extends across the disks and descends
to the word map on \(G\). To see that this map represents the
induced action on free homotopy classes, recall that before filling
the inclusion intertwines the two maps up to homotopy by
\cite[Proposition~3.10]{HT}. Filling kills the inner peripheral
loops, and every loop after filling can be represented away from
the filled points.

\begin{lemma}\label{lem:boundary}
With coherent boundary orientations, the outer boundary words
collectively use every direction of every real edge exactly once.
They are cyclically reduced. A boundary word about a \(p\)-pronged
outer puncture has at least \(p\) letters. Its image under the
substitution, after free and cyclic reduction, is the next boundary
word in its orbit up to cyclic rotation.
\end{lemma}

\begin{proof}
The two sides of each real band are traversed in opposite directions.
After contraction the word follows neighboring half-edges in the
cyclic order at a vertex, where there are at least three nonempty
switch blocks. The next half-edge is therefore distinct from the
incoming one. As in Figure~\ref{fig:track}, each outer cusp lies
between consecutive real half-edges of a single block, since the
corners between infinitesimal half-edges belong to the inner
polygon. The other turns pass from one block to the next across an
infinitesimal edge. This accounts for all cusps and proves the
length bound.

Finally, the surface map preserves the boundary orientations and
permutes the peripheral free homotopy classes. The assertion about
substitution follows because a nontrivial free homotopy class of a
graph has a unique cyclically reduced circuit up to cyclic rotation.
\end{proof}

\subsection{Enumerating edge occurrences}\label{subsec:graph}
To test the peripheral circuits we need a complete list of possible
edge words. In both applications the unsigned characteristic
polynomial and the determinant force the support of \(M\) to
contain two disjoint directed cycles covering all its vertices,
so we can start the enumeration from these cycles.

\begin{lemma}\label{lem:generation}
Fix the two cycle lengths and the traces through power \(N\) of
\(M\) and \(C_{\rm e}\). The following search exhausts the possible
edge words up to relabeling and choice of edge orientations.
\end{lemma}

\begin{proof}
Label the two cycles consecutively in their cyclic orders. Strong
connectivity supplies a crossing each way, and we may rotate the
two sets of labels independently to place a chosen crossing from
the first vertex of the first cycle to the first vertex of the
second. Trying each possibility for the lexicographically least
reverse crossing now gives a strongly connected starting graph.

We add a multiset of further arcs in nondecreasing order with reverse
crossings first, omitting only reverse crossings earlier than the
chosen one. Repetitions are allowed, including copies of the
distinguished arcs. Since the trace of the \(k\)th power counts
rooted closed walks of length \(k\) with occurrences distinguished,
we can reject any excess at a tested power. Each addition increases
at least one such trace because the new arc and an old simple return
path form a circuit of length at most \(N\). This proves termination
and shows that once all traces agree, no strict extension can have
the same data.

More precisely, adding \(i\to j\) increases the trace at \(k\)
by at least \(k\) times the number of old walks from \(j\) to \(i\)
of length \(k-1\). These closed walks use the new occurrence exactly
once, at any of the \(k\) positions. If this lower bound already
causes an excess, the same addition can be omitted at all descendants.
Within a labeled cycle of length \(l\), the arc \(i\to j\) would
give a circuit of length \(1+((i-j)\bmod l)\) with the matching
arcs. This also allows immediate rejection when that length is
below the girth.

To assign signs, observe that reversing the orientation chosen for
a real edge changes the signs at incident arcs by conjugation with
a diagonal sign matrix. We may therefore make all occurrences on
a spanning tree positive, taking the two cycles without their closing
arcs together with the distinguished crossing. Assign the remaining
signs independently, including those on both closing arcs, and test
the signed traces by counting closed walks with the product of the
signs along each walk. Finally, try every distinct ordering of each
signed row, discarding adjacent inverse letters. Trying all orders
accounts for any reversal of word order caused by reorienting a
source edge.
\end{proof}

\subsection{One inner square}
The decisive test for row 8 is whether a short boundary word can
return to itself up to cyclic rotation after three substitutions
and reduction.
\begin{proposition}\label{prop:square}
Row 8 of Table~\ref{tab:models} cannot occur.
\end{proposition}

\begin{proof}
Take the fixed four-prong as the sole inner puncture, leaving the
fixed five-prong and a three-cycle of three-pronged points outside.
There are nine real edges. Since the return rotates the prongs
transitively, the four switches of the inner square form a four-cycle
and every cycle of \(D\) has length divisible by four.

The polynomial \(P\) of Proposition~\ref{prop:two} is irreducible
modulo five, by division by every monic polynomial of degree one
through four over \(\Z/5\Z\). It is therefore irreducible over
\(\Q\). Since \(\lambda\) is an eigenvalue of \(M\), its characteristic
polynomial is \((X-b)P\) for an integer \(b\) of modulus at most
\(\lambda<2\). The first two traces are \(1+b\) and \(-1+b^2\).
A nonnegative integral matrix satisfies
\(\tr(M^2)\geq\tr(M)\) by its diagonal terms. Hence \(b=-1\), and
\[
                \chi_M=X^9-2X^5-2X^4+1 .
\]
The graph \(G\) has one vertex. The permutation of the four outer
peripheral classes has a three-cycle and a fixed point, with the
sum of all four classes zero. Therefore
\[
         \chi_{C_{\rm e}}=(X^3-1)(X^6+X^3+1)=X^9-1 .
\]

Since the determinant of \(M\) is \(-1\), its expansion contains
a negative permutation term. The first three traces rule out cycles
of length below four, so a negative permutation of nine letters
must have type \((4,5)\) under these restrictions. We apply
Lemma~\ref{lem:generation} with these cycles and the two displayed
characteristic polynomials, testing also the periods of \(D\).

By Lemma~\ref{lem:boundary}, the outer boundary words have total
length eighteen. The fixed five-prong uses at least five letters,
leaving at most thirteen for the other three words, so one of them,
say \(v\), has length three or four. Since the three peripheral
classes in this orbit are independent, its abelianization is nonzero
and has exact period three under \(C_{\rm e}\). The word itself
must also return up to cyclic rotation after three substitutions
and reduction.

We first search for the abelianization of \(v\). Because no direction
occurs twice, it has at most four nonzero coordinates, each equal to
\(1\) or \(-1\). Try all nonempty supports of size at most four and
all signs, making the first supported sign positive by inverting the
word if necessary. Retain vectors of exact period three.

If the support has size one or two, the word must contain one
additional inverse pair on an unused edge, whereas for support three
or four no such pair fits. Place the first supported letter first by
a cyclic shift, then try all orders of the other letters that give
cyclically reduced words. We apply three substitutions, freely and
cyclically reducing after each one. None of the \(17\,412\) words
tested returns up to cyclic rotation, contradicting the required
peripheral three-cycle.
\end{proof}

\subsection{Two inner triangles}
For row 9 we can stop before testing for a return, because no six
successive boundary words cover all the directions as required.
\begin{proposition}\label{prop:triangles}
Row 9 of Table~\ref{tab:models} cannot occur.
\end{proposition}

\begin{proof}
All eight singularities are three-pronged, and we take the two-cycle
as the inner punctures and the six-cycle as the outer punctures.
The track has twelve real edges. Since the map exchanges the two
inner triangles and its second iterate rotates each transitively,
their switches form one six-cycle.

Trying all monic divisors of degrees one through six shows that \(Q\)
is irreducible modulo three, so \(\chi_M=Q\). The two vertices
of \(G\) are interchanged, contributing a factor \(X+1\) on the
image of the boundary map, and the six outer punctures are permuted
cyclically.
Since \(A=[-2,2,-2]\), it follows that
\begin{equation}\label{eq:signed}
  \chi_{C_{\rm e}}=A(X)\frac{X^6-1}{X-1}(X+1)=(X^6-1)^2 .
\end{equation}
The signed traces through power twelve are zero except for the
value 12 at powers six and twelve. The unsigned traces are
\[
                0,\ 0,\ 0,\ 0,\ 10,\ 12,\ 14,\ 0,\ 0,\ 20,\ 44,\ 60 .
\]
Now \(\det M=1\), so some permutation term is positive. Since the
girth is five, the only possible positive types are \((5,7)\) and
\((6,6)\). Apply Lemma~\ref{lem:generation} to each type.

Label the switches by \(\Z/6\Z\) in order of their images, so that
the parity classes are the two triangles. Writing \(s(a)\) for the
initial switch of the oriented letter \(a\), we have
\begin{equation}\label{eq:labels}
                         s(D(a))=s(a)+1 .
\end{equation}
In particular every cycle of \(D\) has length divisible by six.
In each component of the functional graph of \(D\) there is one
cycle. Assigning a label to one point of that cycle determines the
other labels in the component by \eqref{eq:labels}. Thus we need
only check consistency around the cycles and try the six additive
shifts in each component, fixing the first shift by global translation.
For consecutive letters \(a,b\) of an image word, require
\(s(\bar a)-s(b)\) to be 2 or 4 modulo six. These are precisely the
differences between distinct switches on the same triangle.

Since the six outer boundary words together have length 24, a shortest
one has length three or four. If it has length four, all six do, so
we may start with the word containing a prescribed direction and
rotate it to begin with that direction. For a turn \(a,b\) of a
boundary word, including its closing turn, the labels \(s(\bar a),s(b)\)
must have the same parity. By the switch-block description in
Lemma~\ref{lem:boundary}, equality of the labels marks a cusp, so
there are exactly three such turns.

We try every cyclically reduced shortest word satisfying these
conditions and using distinct directions. Starting with that word,
we perform five successive substitutions with free and cyclic reduction. We reject the word
if a shorter one occurs or if any direction is used twice among
the six words. By Lemma~\ref{lem:boundary} the six words must cover
all 24 directions, but no starting word passes this test. This
contradicts the required peripheral six-cycle.
\end{proof}

The counts are given in Table~\ref{tab:counts}. Thus
Proposition~\ref{prop:small} and the two peripheral obstructions
give the desired lower bound in genus three.

\begin{table}[htbp]
\caption{The two real-edge searches. The word test for \(P\) checks
return after three iterations. The test for \(Q\) checks coverage
by six successive words.}\label{tab:counts}
\centering
\begin{tabular}{lrr}
\toprule
Stage & \(P\) (nine edges) & \(Q\) (twelve edges)\\
\midrule
Unsigned graphs                  & \(133\) & \(40\,561\)\\
Sign assignments passing traces  & \(352\) & \(180\,794\)\\
Reduced maps passing direction periods & \(2\,380\) & \(218\,535\,218\)\\
Peripheral words tested           & \(17\,412\) & \(8\,783\,208\)\\
Words passing the test            & \(0\) & \(0\)\\
\bottomrule
\end{tabular}
\end{table}

\section{Genus four}\label{sec:four}

In genus four the cover tests leave six possible values below
\(\beta_4\), and the turns at the switches suffice to exclude them
all. Assume \(1<\lambda<\beta_4\). To keep the comparison with the
orientable case explicit, we make a slightly larger list by using
the orientable minimum as cutoff and excluding multiples of its octic.

For each profile we use its even contributions in
\eqref{eq:permutation}, taking the union of the resulting polynomial
lists for each \(s\). The two orbit equations give 560 rows, of
which the rotation test after cyclotomic division excludes 446.
We apply Section~\ref{sec:auxiliary} through period 40, using each
even-length orbit properly contained in \(O\) as a branch set when
\(A(1)\) is odd and the unbranched test when \(A(1)\) is even.
This leaves the 29 rows in \code{g4/Shortlist.md}.

After cyclotomic division the remaining factors all have the form
\eqref{eq:factor} with \(c>0\) and nonzero \(H\) with nonnegative
coefficients. The interval test from genus three gives fourteen
distinct roots above one, which we again label by the lower
endpoints \(n\) in millionths. The decic \(K_4\) has label
\(1261230\), and each of the six smaller labels occurs in just
one row.

\subsection{Nine inner triangles}
Four rows admit a common treatment because the same orbit of nine
inner triangles forces a long cycle of directions. In each row the
three-pronged points form cycles of lengths 3 and 9 with transitive
prong rotations, and we take the latter as inner punctures. The
argument also applies to one larger label in the list. In each case,
\[
 A=(X-1)^2(X^6+X^3+1),\qquad
 \chi_{C_{\rm e}}=(X^9-1)^2,\qquad \chi_M=B .
\]
Among the 36 directions of the 18 real edges there is one cycle
of length 27. If it contains \(r\) opposite pairs, it uses \(27-r\)
vertices, so \(9\le r\le13\). The traces give \(T_d^-=0\) or \(d\)
for each \(d\le13\). We can therefore use Lemma~\ref{lem:block} to
fix the internal steps of each block, placing the first nonempty
block in increasing order of distance at zero by a cyclic shift.
Table~\ref{tab:27} gives the nonzero distances and the results of
Section~\ref{subsec:completion}.

\begin{table}[htbp]
\caption{The 27-cycle. The last row is above the needed cutoff.
An endpoint assignment specifies the first and last occurrences
in all rows.}\label{tab:27}
\centering\small
\begin{tabular}{rcrrr}
\toprule
\(n\)&Distances&Pairings&Completed graphs&Endpoint assignments\\
\midrule
1218213 & \(8,10\)&10&27&27\\
1224065 & \(7,11\)&10&53&56\\
1252921 & \(5,10,13\)&633&28&32\\
1259600 & \(8,9,10\)&376&107540&977548\\
1265629 & \(7,9,11\)&506&489545&5931034\\
\bottomrule
\end{tabular}
\end{table}

Since the determinant is one and the first four unsigned traces
vanish, a positive permutation term has two cycles. Each meets the
projected 27-cycle because at most four vertices are missing.
During completion we propagate switch labels backwards for nine
steps, one for each direction outside the cycle. No endpoint
assignment permits all the required turns of difference
\(\pm9\bmod27\).

\subsection{Two switch orbits}
To exclude the last two profiles we have to impose the turn
conditions on two switch orbits simultaneously. Each profile has
an orbit of \(m\) three-prongs and fixed singularities with \(p,q\)
prongs, all with transitive rotations.
\[
\begin{array}{c|c|l|l}
 n &(m,p,q)&A&B\\ \hline
1236907 &(8,5,3)&X^8-X^5-X^3+1&X^{16}-X^{13}-X^{11}-X^5-X^3+1\\
1251413 &(4,7,5)&X^8+X^4+1&X^{12}-2X^7-2X^5+1
\end{array}
\]
Taking the triangles and the \(p\)-gon as inner punctures and the
\(q\)-prong as outer gives \(N=m+8\) real edges. By
Lemma~\ref{lem:chains} we have \(\chi_{C_{\rm e}}=A(X)(X^m-1)\)
and \(\chi_M=B\). The \(3m+p\) switches form cycles of lengths
\(3m,p\), and the difference \(2N-(3m+p)\) is respectively 3 and 5.
In each case this is less than either switch period, so \(D\) has
exactly these two cycles.

For periods 24 and 5, the only nonzero \(T_d^-\) through length
12 is \(T_{11}^-=11\). This rules out both antipodal pairs and
pairs within the 5-cycle. On the long cycle Lemma~\ref{lem:block}
gives pairs \((i,i+11)\), \(0\le i<r\), after a shift, with
\(8\le r\le11\). If the 5-cycle shares \(s'\) vertices with the
longer cycle, it uses the opposite directions of \(s'\) unpaired
positions and adds \(5-s'\) vertices. Thus
\[
             13-r\le s'\le\min(5,24-2r).
\]
We try all choices of distinct shared letters and all placements on
the short cycle, starting with the least shared letter. Since the
cycles meet, the projection is strongly connected. If both readings
prescribe the same occurrence, the row must be a singleton. At a
shared vertex, a second copy could replace the first in the positive
5-walk, contradicting uniqueness up to rotation since \(T_5^+=5\).
For a pair on the long cycle the unique negative 11-walk gives the
same argument. The enumeration checks that every starting graph
passing the trace ceilings through 16 already has all sixteen vertices.

For periods 12 and 7, we can instead start with a covering
permutation. The only positive unsigned traces through seven are at
five and seven, so with \(\det M=1\) a positive permutation term
must have type \((5,7)\). We take these cycles and a crossing each
way, rotating the labels so that one crossing runs from the first
vertex of the five-cycle to the first vertex of the seven-cycle.
After normalizing signs on the spanning tree as in
Lemma~\ref{lem:generation}, we try every reverse crossing and all
eight choices of signs for it and the closing arcs.

From these starting graphs both searches add signed arcs as
multisets in nondecreasing order with the walk bounds through \(N\).
At equality we try all row orders respecting the prescribed ends,
checking the two cycles of \(D\) and the turn conditions of
Section~\ref{subsec:turns}. Since these conditions depend only on
differences within a switch orbit, the two independent shifts of
labels do not affect them. The counts are
\[
\begin{array}{c|rrrrr}
n&\text{Starts}&\text{Passing}&\text{Graphs}&\text{Orders}&
\text{Correct periods}\\ \hline
1236907&1924&16&237&727&573\\
1251413&280&56&948&34528&1316 .
\end{array}
\]
No order with the correct periods passes the turn test, which
excludes the last two possibilities in genus four.

\section{Genus five}\label{sec:five}
In genus five the auxiliary covers alone finish the proof. A single
long singular orbit leaves the first thirteen iterates free of
singular contributions, so we can recover the relevant coefficients
from just five regular orbits.

Suppose \(1<\lambda<\beta_5\). Applying the even-profile test of
Section~\ref{subsec:primitive} with \(W=16-s\) and excluding multiples
of \(K_5\) leaves only three rows that pass \eqref{eq:base} through
period 40. They share one orbit of sixteen three-prongs with
transitive rotation and the same polynomial
\[
 B(X)=(X-1)^2F(X),\qquad F(X)=X^{22}-X^{16}-2X^{11}-X^6+1.
\]
In particular \(F(\lambda)=0\), so our aim is to force a root
of modulus \(\lambda\) on an auxiliary summand. The regular counts
through period 13 vanish except for those displayed below.
\[
\begin{array}{l|ccc}
 A &(P_1,N_1)&(P_6,N_6)&(P_{11},N_{11})\\ \hline
 {}[-4,6,-4,1,0] &(2,0)&(0,1)&(1,1)\\
 {}[-2,0,2,-1,0] &(1,1)&(1,0)&(1,1)\\
 {}[0,-2,0,1,0] &(0,2)&(0,1)&(1,1)
\end{array}
\]
Since \(A(1)=0\) in each case, we use a nonzero invariant character
on the closed surface, giving polynomials \(C,D\) of degrees 8
and 24 by Lemma~\ref{lem:newpolys}. Order the five regular orbits
by length \(j_i\), taking the preserving eleven-cycle first among
those of length eleven. If \(w_i\) is the local unstable sign
and \(e_i\) the sheet sign, then \(w_3=-w_1w_2,\ w_4=1,\ w_5=-1\).

No singular point is fixed by the first thirteen iterates. We can
therefore use the negative logarithmic derivative to express
\eqref{eq:twisted} as the following identities modulo \(t^{14}\).
\[
 C(t)\equiv\prod_i(1-w_i e_i t^{j_i}),\qquad
 D(t)\equiv\prod_i(1-e_i t^{j_i}),\qquad
 (j_1,\ldots,j_5)=(1,1,6,11,11).
\]
The coefficients of \(t^8,t^{11}\) in \(C\) are 1 and 0, forcing
\(e_3=e_1e_2\) and \(e_4=e_5=z\). Equating the coefficients of
\(t^{11},t^{13}\) in \(D\) gives \(-2z=-2ze_1e_2\), so
\(e_1=e_2=e\) and \(e_3=1\). These comparisons reduce the
32 choices first to eight and then to four, in each of which
\[
                       D(t)=(1-et)^2 F(zt).
\]
Indeed, both sides are reciprocal of degree 24 and their coefficients
through degree 12 agree. Since \(F(\lambda)=0\), it follows that
\(z\lambda\) is a root of \(D\), contradicting Lemma~\ref{lem:newpolys}.

\section{Genus six}\label{sec:six}
Of the three rows in genus six, one fails on a branched cover
and two require the turn test on a single cycle of directions.
Suppose \(1<\lambda<\beta_6\). We use \eqref{eq:budget} with
\(W=20-s\), excluding multiples of \(K_6\). Starting with 1,037
base polynomials, the orbit test through period 60 leaves one row
with \(s=14\) and two with \(s=20\).

\subsection{A branched test through eleven iterates}
In the first row, branching over the longest singular orbit makes
the smaller auxiliary polynomial short enough to fix its traces
after just six iterates. The profile consists of fixed points with
3, 4 and 7 prongs and a twelve-cycle of three-prongs, all with
transitive rotations. Here \(A=[1,1,0,-1,-1,-1]\) has \(A(1)=1\),
and removing cyclotomic factors from \(B\) leaves \(K_7\).
Taking the twelve-cycle as the branch locus for \(\chi\) leaves
the fixed 3- and 7-prongs as the branch locus for \(\chi+w\),
so \(C,D\) have degrees 22 and 12.

Through period 11 the only regular orbits are a reversing nine-cycle
and a preserving eleven-cycle. Assign the five sheet signs in order
of the 3-, 4- and 7-prongs, the nine-cycle and the eleven-cycle.
For a fixed singularity we multiply its contributions to \(U_k,V_k\)
by the \(k\)th power of its sheet sign, while the regular contributions
at 9 and 11 are respectively \((-9e,9e)\) and \((11e,11e)\) with
the corresponding signs \(e\).

Of the 32 choices, only \(\pm(1,-1,1,-1,1)\) give traces through
period 11 consistent with the reciprocal \(D\) determined by the
first six traces. In both cases the eleven traces determining \(C\)
force divisibility by \(K_7(X)\) or \(K_7(-X)\), contradicting
Lemma~\ref{lem:newpolys}.

\subsection{Fifteen inner triangles}
The other two rows have the same signed polynomial on real edges,
so a single search with two choices of unsigned traces suffices.
Their three-pronged points form cycles of lengths 5 and 15 with
transitive rotations. To describe the unsigned polynomials here
and in the next three genera, write
\[
 B_{m,q,j}=X^{2m}-2X^{m+j}-qX^m-2X^{m-j}+1.
\]
Here \(A=(X-1)^2(X^{10}+X^5+1)\) and \(B=B_{15,2,j}\),
\(j=1,2\). Taking the fifteen-cycle as inner punctures gives the
polynomials \(B\) and \((X^{15}-1)^2\) on the 30 real edges for
unsigned and signed counts respectively.

There is one 45-cycle on the 60 directions, with 15 to 22 opposite
pairs. Through distance 22 the only nonzero negative counts are at
\(15\pm j\), each equal to the distance itself, so
Lemma~\ref{lem:block} applies. Since the girth is at least 13
and at most seven vertices are missing, the positive permutation
term has two cycles, both meeting the projection. The completion
procedure of Section~\ref{subsec:completion} gives
\[
\begin{array}{c|c|rrr}
 j&\text{Distances}&\text{Pairings}&\text{Graphs}&\text{Endpoints}\\ \hline
 1&14,16&16&80&80\\
 2&13,17&16&210&211 .
\end{array}
\]
No assignment permits turns of difference \(\pm15\bmod45\) in
every row. This excludes both profiles with \(s=20\).

\section{Genus seven}\label{sec:seven}
In genus seven we first use the moment test to restrict \(B\).
Of the nine rows that remain after the cover tests, four fail by
a count of loops and the others require the turn conditions on one
or two cycles of directions.

Assume \(1<\lambda<\beta_7\) and set \(W=24-s\).
After applying the moment test to \(B\) and discarding multiples
of \(K_7\), we generate the even orbits before the odd ones.
The 23 rows through period 72 reduce under the auxiliary covers
at the same cutoff to nine, one each at \(s=20,22\) and seven at
\(s=24\). All their prong counts are odd and all singular first
returns rotate transitively.

\subsection{Four rows with loops}
In four rows the loops already account for every allowed walk of
length 37, leaving no room for a walk that visits another vertex.
Take the nineteen-cycle of three-prongs as inner punctures and the
five-cycle of three-prongs as outer. There are 36 real edges, and
in each row \(\tr M=\tr M^{37}=2\). Repeating each of the two loops
gives two rooted walks of length 37. Yet strong connectivity gives
a simple cycle of length between 2 and 36 through a vertex with a
loop. Following this cycle and repeating the loop to fill out length
37 gives another walk, a contradiction.

\subsection{Three rows with eighteen inner triangles}
Three more rows reduce to the same pairing problem as in genus six,
now on a cycle of length 54. With the eighteen-cycle as inner
punctures and the six-cycle as outer, we have \(B=B_{18,2,j}\)
and \(\chi_{C_{\rm e}}=(X^{18}-1)^2\) for \(j=1,5,7\).
The single 54-cycle on the 72 directions contains at least 18
pairs. Through length 27 each nonzero negative count equals its
index, giving the following distances and search results.
\[
\begin{array}{c|c|rrr}
 j&\text{Distances}&\text{Pairings}&\text{Graphs}&\text{Endpoints}\\ \hline
 1&17,19&19&121&121\\
 5&13,23,26&14140&321&327\\
 7&11,22,25&11974&351&601 .
\end{array}
\]
There are no antipodal pairs, and the girth is at least 11,
more than the maximum of nine missing vertices. Hence the two
cycles of the positive permutation term both meet the projection.
No order in Section~\ref{subsec:completion} permits the required turns.

\subsection{Two overlapping cycles}\label{subsec:overlap}
In the last two rows the two cycles of directions have to share
underlying edges. We describe how this overlap constrains the walk
counts, since we will need the same argument in the next two genera.

Write \((m,l,p,o,q)\) for a profile with three orbits, comprising
\(m\) inner triangles, \(l\) inner \(p\)-gons and \(o\) outer
\(q\)-prongs. Here \(m\) is the longer inner period, all prong counts
are odd and the rotations are transitive. Write
\[
        N=2g-2+m+l+o,\qquad L=3m,\qquad S=pl .
\]
In each application \(0\le 2N-L-S<S<L\), so the only cycles of
\(D\) have lengths \(L,S\). The two genus-seven cases have parameters
\((17,4,3,1,5)\) and \((16,3,3,1,7)\).

For any long-cycle pair at distance \(i\) both \(T_i^-\) and
\(T_{L-i}^-\) must be positive, using the two complementary segments.
The traces give just one such \(d\le L/2\), with \(S<2d<L\)
and \(T_d^-=d\). There is no negative walk of length at most
\(S/2\), and \(T_S^+=S\). Thus the short cycle projects to a simple
positive cycle, unique up to rotation at its length and sign.
By Lemma~\ref{lem:block}, after a shift the pairs on the long cycle
are exactly
\[
       (i,i+d),\qquad 0\le i<r,\quad L-N\le r\le d .
\]
The projections meet because \(L-d+S>N\). Each short position
either uses a new vertex or takes the direction opposite to an
unpaired long position, so at least \(L-r+S-N\) positions must
be shared. We start the short cycle at the least long index shared,
numbering and orienting all new edges in order of appearance.

Two shared vertices separated in the forward direction by \(i\)
long steps and \(j\) short steps require positive walks of lengths
\begin{equation}\label{eq:mixed}
                       i+S-j,\qquad L-i+j .
\end{equation}
Indeed, taking a segment on one cycle and returning along the other
causes two direction changes, one at each shared end, which cancel.
We impose these tests as we choose the shared positions.

Project both cycles, starting with one copy of each required signed
arc. When the ends of a row prescribe the same occurrence, uniqueness
at \(d\) or at \(S\) forces the row to be a singleton, as for the
24-cycle and 5-cycle in genus four. We reject any excess of rooted
walks of either sign through \(N\). The calculation checks that
every passing projection spans all \(N\) vertices, and each is
strongly connected because the cycles meet. We can therefore
complete the graph by signed arcs using the walk deficits, try the
orders respecting both readings, and test the periods and turns.
On each switch orbit here the step is a third of its length up to
sign. The counts are
\[
\begin{array}{rrr|rrrrr}
 L&S&d&\text{Starts}&\text{Passing}&\text{Graphs}&\text{Orders}&
 \text{Correct periods}\\ \hline
 51&12&22&6844&36&879&2147&1745\\
 48&9&23&16622&64&2121&3425&3271 .
\end{array}
\]
No order with the required periods permits all turns, completing
the genus-seven proof.

\section{Genus eight}\label{sec:eight}

In genus eight the short-cycle test removes most of the rows left
by the covers. To apply it when the singularities form a single
orbit we will mark a regular orbit as well, and to control
pairs on a 63-cycle we will use the intersection form.

Assume \(1<\lambda<\beta_8\). There are 5,103 possibilities for
\(A\). For \(B\) we use both tests in \eqref{eq:budget} with
\(W=28-s\), the reduced even profiles for \(0<W\le12\), and the
moment test, excluding multiples of \(K_8\). Of the 2,024 rows
passing the orbit equations through period 84, the auxiliary covers
leave 621. Applying Lemma~\ref{lem:meet} whenever there are at least
two singular orbits reduces the list to 28 rows in three groups.

\subsection{Marking one more orbit}
In eighteen rows all singularities form a single orbit of 28
three-prongs, so the punctures cannot yet be split into two
nonempty invariant sets. In twelve of these rows we also puncture
at a regular two-cycle. In the other six there are two regular
fixed points, so we puncture at one of them. We take the 28-cycle
as the inner punctures and the additional orbit as the outer set,
choosing a preserving return if both types are available at the
chosen length.

For an extra orbit of length \(l\) the graph has \(42+l\le44\)
vertices. Applying Lemma~\ref{lem:chains} with the extra punctures
shows that each graph has a loop, yet the unsigned primitive count
vanishes at length 45 in eight of the two-cycle cases and at length
46 in all ten other cases. This contradicts Lemma~\ref{lem:meet}
with \(d=1\). To see the contradiction directly, take a simple cycle
leaving a loop vertex and returning there. Inserting copies of the
loop extends the walk to any length above 44, and the walk remains
primitive because an arc on the simple cycle occurs exactly once.

\subsection{A seven-cycle and a twenty-one-cycle}\label{subsec:63}
For the seven rows with singular orbits of lengths 7 and 21, we
can bound the number of opposite pairs at distance 21 by turning
the corresponding edges into disjoint simple closed curves.

All singularities are three-pronged with transitive rotations.
Taking the longer orbit as inner gives \(B=B_{21,q,j}\) and
\(\chi_{C_{\rm e}}=(X^{21}-1)^2\), with parameters in
Table~\ref{tab:63}. On the 84 directions there is one 63-cycle
with at least 21 opposite pairs. Through length 31 the Newton sums
give negative counts that are zero or equal to their index, so
Lemma~\ref{lem:block} applies. Since the girth is at least 13,
more than the maximum of ten omitted vertices, a positive permutation
term has two cycles, both meeting the projection.

\begin{lemma}\label{lem:isotropic}
If the inner punctures are a transitive orbit of \(m\) triangles
with transitive return on their prongs, and there are \(o\) outer
punctures, any \(3m\)-cycle of directions has at most \(g+o-1\)
pairs at distance \(m\).
\end{lemma}
\begin{proof}
The ends of each such real edge are at distinct switches of the
same triangle, so joining them along the triangle produces a simple
closed curve in the track. Since the cycle visits each of the
\(3m\) switches once, no triangle contains two such pairs. The
curves are therefore disjoint.

To see that the curves are independent in rational homology of the
punctured surface, read off the coefficient of each corresponding
real edge in the spine. These coefficients vanish on all inner
peripheral classes, so independence persists on filling the inner
punctures. Filling the remaining punctures kills at most \(o-1\)
dimensions, while on the closed surface disjointness makes the image
isotropic for the intersection pairing and thus of dimension at
most \(g\).
\end{proof}

Thus at most 14 pairs have distance 21. We impose this bound in
the permutation search of Section~\ref{subsec:completion}, using
primitive walk deficits through 42 and turn step \(\pm21\bmod63\).
No endpoint choice permits all turns.

\begin{table}[htbp]
\caption{Genus eight. Completions of the 63-cycle after the bound
on distance-21 pairs.}\label{tab:63}
\centering
\begin{tabular}{ccrrr}
\toprule
\(q\)&\(j\)&Pairings&Completed graphs&Endpoint assignments\\
\midrule
2&1&22&171&171\\
2&2&22&477&478\\
2&4&22&547&552\\
2&5&22&531&537\\
2&8&23170&528&756\\
4&1&2141&0&0\\
4&2&3606&0&0\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Two inner orbits}
The last three rows again require two overlapping cycles, but now
the shorter orbit can consist of pentagons. In the notation of
Section~\ref{subsec:overlap}, their parameters \((m,l,p,o,q)\) are
\[
           (17,2,5,1,7),\qquad(19,2,5,3,3),\qquad(19,4,3,1,7).
\]
All the trace and size conditions hold, and each passing projection
again spans the graph. The step in the shorter orbit is \(\pm l\)
for triangles and either \(\pm l\) or \(\pm 2l\) for pentagons.
In the latter case we try both choices, requiring the same choice
to work at every turn there. The results are
\[
\begin{array}{rrr|rrrrr}
 L&S&d&\text{Starts}&\text{Passing}&\text{Graphs}&\text{Orders}&
 \text{Correct periods}\\ \hline
51&10&24&20451&64&2178&3499&3345\\
57&10&28&87487&100&4606&6653&6499\\
57&12&26&25242&64&2274&3626&3472 .
\end{array}
\]
No order with the required periods admits all turns, completing
the proof in genus eight.

\section{Genus nine}\label{sec:nine}
We first use the degree of the homology action to eliminate the
orientable case and the two smallest values of \(s\). We then
handle profiles with at most two singular orbits directly. To
reach all remaining profiles, we use a congruence that restricts
the polynomials before the prong counts are known.
\subsection{The degree-eighteen bound}
A single spectral bound will exclude the orientable case on the
base surface and the cases \(s=0,2\) on the orientation cover.
\begin{proposition}\label{prop:18}
Let \(P\) be monic, integral and reciprocal of degree 18, with a
strictly dominant positive real root \(\lambda>1\). Then
\(\lambda\ge\beta_9\).
\end{proposition}
\begin{proof}
Assuming \(\lambda\le\beta_9\), we apply Section~\ref{sec:finite}
with \(R=1092825/10^6\). We use the full signed trace ranges,
exact Taylor tests of both signs, the negative coefficient test at
two and the rotation test after cyclotomic division. Eight
polynomials pass, including \(K_9\).

For each of the other seven, \(Q(2+Y)\) has negative constant term
and nonnegative coefficients of positive degree, so \(P\) has
exactly one real root above one. Exact substitution gives
\(P(n/10^6)<0<P((n+1)/10^6)\) at the following \(n\).
We can therefore repeat the trace bound with the smaller radius
\(r=(n+1)/10^6\). The last two columns show where
\eqref{eq:tracebound} fails in each case.
\[
\begin{array}{r|rrr}
 n&k&t_k(P)&\lfloor9(r^k+r^{-k})\rfloor\\ \hline
1057733&31&60&52\\
1061047&13&25&23\\
1065958&54&293&283\\
1072206&48&267&255\\
1078860&46&346&295\\
1081529&68&1902&1857\\
1086448&69&2921&2747
\end{array}
\]
This leaves only \(K_9\).
\end{proof}

For orientable foliations the homology action or its negative has
the stretch factor as a strictly dominant eigenvalue
\cite[Lemma~4.3(b)]{BB}. Since both actions preserve the intersection
form, Proposition~\ref{prop:18} shows that any \(1<\lambda<\beta_9\)
must come from nonorientable foliations. Moreover \(s=2\) would
give \(\deg B=18\), and for \(s=0\) we could multiply \(B\) by
\((X-1)^2\) to reach the same degree. Applying the proposition again
therefore gives \(s\ge4\).

\subsection{At most two singular orbits}
For profiles with at most two singular orbits, we can eliminate
base actions as the prefix of \(B\) grows by isolating the number
of reversing returns in the two orbit equations.

We begin with \(10\,645\) base candidates. The lower bound \(-100\)
on the primitive counts through degree nine imposes no extra
restriction in their enumeration, since each of the first nine
absolute trace bounds is at most 25 and each index has at most
four divisors. We use the spectral tests of Section~\ref{sec:finite},
excluding multiples of \(K_9\) from \(B\).

List the profiles of total order 32 with at most two orbits
and \(s\ge4\). For the test at a fixed profile, define
\[
           D_k(z)=\sum_{2^i\mid k}\widehat z_{k/2^i}.
\]
Subtracting the two equations \eqref{eq:base} and applying divisor
inversion to the difference of the regular counts gives
\(2kN_k-kN_{k/2}\), with the second term zero for odd \(k\).
The sum along the powers of two now telescopes, so
\[
 D_k(b)+D_k(U-V)-D_k(a-2)=2kN_k,\qquad
 0\le 2kN_k\le 2(\widehat b_k-\widehat V_k).
\]
Here \(a-2\) denotes the sequence \(a_i-2\). At each index we
test the range and divisibility by \(2k\) for every remaining
\(A\), dropping the prefix if the list becomes empty. Requiring
the exact orbit equations through period 96 leaves \(8\,414\) rows.

We next apply Lemma~\ref{lem:meet}. In the single-orbit case we
puncture at one additional regular orbit, trying each available
length through five and each available sign, one marking at a time.
Since an actual map must pass for every marking, any failure suffices
to exclude the row. This leaves 29 rows, of which seven pass the
auxiliary test through period 96.

All rotations are transitive. One row has a four-cycle of five-prongs
and a twenty-cycle of three-prongs, while the other six have eight-
and twenty-four-cycles of three-prongs. In each case we use the
longer orbit as inner punctures. It consists of \(m\) triangles
where \(2m=\deg B\), and
\[
              \chi_M=B_{m,q,j},\qquad \chi_{C_{\rm e}}=(X^m-1)^2 .
\]
The parameters and results are
\[
\begin{array}{rrr|rrr}
m&q&j&\text{Pairings}&\text{Graphs}&\text{Endpoints}\\ \hline
20&2&1&21&171&172\\
24&2&1&25&230&230\\
24&2&5&25&795&801\\
24&2&7&45798&713&721\\
24&2&11&23024&389&391\\
24&4&1&2830&0&0\\
24&4&5&12771&0&0 .
\end{array}
\]
The \(4m\) directions have a unique \(3m\)-cycle with at least \(m\)
pairs. Through length \(3m/2\) every negative count is zero or its
index, and the final one is zero, ruling out antipodal pairs.
The girth is at least 19 for \(m=20\) and 13 for \(m=24\), exceeding
\(m/2\) in both cases. This forces two permutation cycles meeting
the projection.

For \(m=20\) there is no pair at distance 20, and we apply
Section~\ref{subsec:completion} using all rooted walks through 40.
For \(m=24\), Lemma~\ref{lem:isotropic} gives a bound of
\(9+8-1=16\) pairs at distance 24. We use primitive deficits through
62 if \(j=11\) and 48 otherwise. In neither case does an endpoint
assignment permit turns of step \(\pm m\bmod 3m\) in every row.

\subsection{The congruence from odd-pronged points}
The key to treating an arbitrary number of singular orbits is that
the two homology polynomials are related modulo two by the lengths
of the odd-pronged orbits alone. If \(\mathcal O\) is the multiset
of those lengths, then
\begin{equation}\label{eq:parity}
          (1+X)^2 B(X)=A(X)\prod_{l\in\mathcal O}(1+X^l)
                      \qquad\text{in }\F[X].
\end{equation}
Indeed, let \(J\) list the lengths of regular and even-pronged
singular orbits reversing the local unstable orientation on return.
Subtracting the two index counts gives
\[
 b_k-a_k=-2+\sum_{\substack{l\in\mathcal O\\l\mid k}}l+
       2\sum_{\substack{l\in J\\l\mid k,\ k/l\ \mathrm{odd}}}l.
\]
Thus, as a formal series with integral coefficients,
\[
 \frac{B(X)}{A(X)}
  =\frac{\prod_{l\in\mathcal O}(1-X^l)}{(1-X)^2}
     \prod_{l\in J}\frac{1-X^l}{1+X^l}.
\]
To verify the identity, take logarithmic derivatives over the
rationals and use reciprocity and constant term one. Only finitely
many factors contribute to each degree, so we can reduce the series
modulo two. The factors indexed by \(J\) then disappear, giving
\eqref{eq:parity}.

There are 229 residues of the base polynomials. To find the possible
products in \eqref{eq:parity}, we consider all partitions of \(s\)
and keep one copy of each residue. Starting with 1 at weight zero,
process the part sizes \(l\) in increasing order. For each \(l\),
update weights \(i=l,\ldots,s\) in increasing order by multiplying
the products at weight \(i-l\) by \(1+X^l\). This order allows
repetitions. Every product at weight \(s\) is divisible by
\((1+X)^2\), since each part supplies a factor \(1+X\) and in a
one-part partition \(1+X^s=(1+X^{s/2})^2\). We multiply the
quotients by all base residues and record the permissible prefixes
through half the degree of \(B\).

We combine this prefix restriction with both tests of
\eqref{eq:budget} for \(W=32-s\) and the reduced even profiles when
\(0<W\le12\). Once the singular orbits are known, we impose
\eqref{eq:parity} again with their specific lengths. For fixed
\(B\) and lengths, at most one base residue can work because the
polynomial ring is a domain.

The full regular test through period 96 leaves \(8\,462\) rows,
including the \(8\,414\) with at most two orbits already covered
above. Of the 48 others, 44 fail Lemma~\ref{lem:meet} and four
pass both that test and the auxiliary cover test.

\subsection{The last four profiles}
To finish the proof we refine the overlap test of
Section~\ref{subsec:overlap} by following walks that use both cycles.
The four profiles have parameters
\[
 (19,2,5,1,9),\quad (20,1,11,3,3),\quad
 (22,5,3,1,7),\quad (23,6,3,1,5).
\]
All the size and trace hypotheses hold. Here it matters that
\emph{both} segments of a pair are negative walks. For \(L=69\),
for example, \(T_{33}^-=33\) but \(T_{36}^-=0\), so a pair at
distance 33 is impossible. We make three further tests when
matching positions.

First, a shared vertex occurs only once on each cycle, so each
mixed walk in \eqref{eq:mixed} visits its starting vertex only
once before returning. Both positive walks are therefore primitive,
allowing us to use the primitive positive counts through \(L+S\).

Second, the available long positions are in \([r,d)\) and
\([d+r,L)\). For two shared positions in one interval, take them
in increasing order, at distance \(i\), with \(j\) the forward
distance between their partners on the short cycle. The segment
lies on a negative walk of length \(D=d\) or \(D=L-d\), respectively,
from the pair at \(0,d\). Replacing it by the short segment causes
two direction reversals, so we need a negative walk at \(D-i+j\).

Third, when \(i=j\) in \eqref{eq:mixed}, the walk of length \(S\)
is the unique projected short cycle. The segments must therefore
agree arc by arc, with every intermediate position shared in the
same alignment. This gives a test as we construct the short cycle
in order. If a new match has equal separation from an earlier match,
its immediate predecessor must already match the preceding long
position.

The resulting counts of starts, before and after the signed trace
ceilings through \(N\), are
\[
\begin{array}{rrr|rr}
 L&S&d&\text{Starts}&\text{Passing}\\ \hline
 57&10&28&670&100\\
 60&11&29&670&100\\
 66&15&29&302&64\\
 69&18&28&111&36 .
\end{array}
\]
Since every passing projection spans all \(N\) vertices, we can
complete the graph and order the letters as in
Section~\ref{subsec:overlap}, allowing all five steps up to sign on
the eleven-gon. No ordering permits all the required turns.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:main}]
The degree-eighteen bound and the orientable bounds of the
introduction justify the reduction to nonorientable foliations in
every genus considered. The preceding cases exclude all such maps
below the respective \(\beta_g\), while the known examples realize
each \(\beta_g\). This proves equality in all seven genera.
The root checks in Section~\ref{sec:replay} give the intervals in
Table~\ref{tab:answers}.
\end{proof}

\section{Computations and replay}\label{sec:replay}

To reproduce the proof, one needs both the finite searches that
exclude rows and the arithmetic checks that identify the roots.
The accompanying archive, DOI \nolinkurl{10.5281/zenodo.25897058},
supplies the programs and arithmetic proofs in the directory
\code{code}. The geometric reductions and the arguments that the
searches exhaust the necessary cases are given in the paper.

\subsection{Reproducing the finite searches}
A single command runs the finite searches in genus order and
checks the intermediate counts against the accompanying tables.
In \code{code}, run \code{./verify.sh} using a POSIX shell, Python
3.10 or later (standard library only), and a C++20 compiler supporting
the 128-bit integer types. The script builds the executables in a
fresh directory and stops on failure. To retain the intermediate
data, use \code{./verify.sh finite results} with a fresh results
directory. The partitioned searches write each piece to a temporary
file before renaming it, so completed pieces can be reused after
an interruption if the inputs are unchanged. No approximate root
finder is involved.

In \code{g3}, the files \code{branched.py} and \code{twists.py}
check the data of Tables~\ref{tab:roots} and~\ref{tab:models}
and the two auxiliary survivors, while \code{verify.py} computes
the trace targets for the real-edge searches. In \code{g4},
\code{minimum.py} calls the polynomial and auxiliary tests of
\code{shortlist.py} and the triangle enumeration before completing
the final two cases. Both directories use the equations in the Lean
files to define the root intervals.

In \code{g5-9}, the drivers \code{five.py} through \code{eight.py}
each check one genus, while \code{orientable.py},
\code{nine_orbits.py} and \code{nine.py} divide the genus-nine
calculation into the three stages of Section~\ref{sec:nine}.
The intermediate counts in the Markdown tables can include equivalent
labelings of a single graph.

\subsection{Partitioning the search}
We divide the larger searches into pieces so that each partial
choice and all its continuations are assigned to a single piece.
For the spectrum searches of genera eight and nine, we distribute
surviving prefixes of six traces cyclically in enumeration order,
starting at zero. In genus eight we use 32 pieces for \(18\le m\le21\),
eight for \(14\le m\le17\) and one below that. For the genus-nine
congruence search we use 16 for \(22\le m\le24\), four for
\(18\le m\le21\) and one below that. Two threads divide a piece
into the two progressions with twice the step.

To store the congruence data we mark all prefixes of permissible
words, using a leading bit to indicate the length. The largest
such index is below \(2^{25}\). When testing cyclotomic divisibility
by a polynomial \(F\), we can skip division if \(F(3)\) does not
divide the original \(B(3)\), since any quotient tested divides \(B\).

For the 63- and 72-cycles we distribute the block placements cyclically
before graph completion, with 16 pieces for \(q=2\) and 512 for
\(q=4\). Each placement goes to one piece and is counted only after
applying the bound of Lemma~\ref{lem:isotropic}. On reassembly
\code{blocks.py} checks the input trace vectors.

\subsection{Integer bounds}
To justify the compiled searches, we bound the sizes of the integers
they use and explain why rounding cannot exclude a valid candidate.
The Python programs use arbitrary-precision integers and rational
numbers.

In the reciprocal search the root bound gives an absolute coefficient
bound of \(\lfloor\binom{2m}{i}R^i\rfloor\) at index \(i\). In the
translated coefficient of degree \(m-k\) the weight of the new \(c_k\)
is one. We compute the earlier weights exactly, multiply by \(10^9\)
and round down. Before multiplying each resulting integer by its
signed coefficient, we increase the integer by one if the coefficient
is positive. Adding the scaled new term then gives an upper bound,
so a nonpositive result excludes the prefix. We apply the test for
each sign, using the fact that the positive-translation test is
decreasing as the new trace increases. Section~\ref{subsec:moment}
describes the rounding of the multipliers in the moment test.

The following limits are checked at input or follow from the
degree ranges in use. For \(m\le21\) the first \(m\) traces have
magnitude at most \(10^3\), the coefficient bounds at most \(10^{13}\)
and the scaled weight floors at most \(10^{18}\).
For \(22\le m\le24\) the corresponding limits are
\(250,3\cdot10^{14},3\cdot10^{18}\). In either range the absolute
sum in the prefix convolution is at most \(1.8\cdot10^{18}\), so
Newton numerators and loop increments fit signed 64-bit arithmetic.
The Taylor sums use signed 128-bit integers, with absolute sums below
\(3\cdot10^{34}\). At the shift by two the integer weights are at
most \(10^{12}\).

Subsequent Newton sums use at most 49 terms with previously accepted
traces of magnitude at most \(10^9\), and the program checks their
range before narrowing. Divisor inversion uses at most 100 traces of
magnitude at most \(10^9\), so each partial sum in divisor subtraction
has magnitude at most \(101\cdot10^{11}\). The dyadic sums involve
at most seven such terms.

In the integer Toeplitz test the entries have magnitude at most
\(24\cdot10^7+48000\), so the absolute sums in the two forms are at
most \(24^2\cdot4096^2(24\cdot10^7+48000)<2.33\cdot10^{18}\).
For an accepted test the cross term has magnitude at most the norm
\(H\). Integer division by \(1+\lfloor H/65536\rfloor\) therefore
gives a ratio bounded by 65536 in magnitude for the vector update,
keeping these operations within signed 64-bit integers.

For the genus-three twelve-edge search the largest target trace is
60, and counting stops as soon as the number of closed walks exceeds
its target. By Lemma~\ref{lem:generation}, for a proposed arc it
suffices to count length-\((k-1)\) return paths up to the target
trace at \(k\) plus one. A bit mask records the occurrences that a
walk uses an odd number of times, and the program stops with an
error if the number of free signs reaches 63. Cumulative statistics
do not affect pruning.

In the triangle searches the input traces have magnitude at most
\(10\,000\), and closed walks are counted exactly up to the first
excess. When using primitive deficits the program subtracts the
rooted deficits at shorter periods from the counts at all their
multiples, transferring each sign to its corresponding power.
Every path-count test for a new walk uses only a lower bound, so
the program may stop increasing those path counts at 250. Since
the maximum length checked in these compiled searches is 62 and
the maximum number of directions is 96, length masks use 64 bits
and direction masks use up to 128 bits.

To compute return paths faster, the program for genera six to nine
follows the forced path from each vertex to the first vertex with
more than one outgoing occurrence or to vertex zero. Strong
connectivity ensures that this procedure stops. A path either ends
strictly before the stop or uses the entire forced segment and
continues from the stop. In particular every nonempty closed walk
uses the whole initial segment, and this decomposition preserves
lengths, signs and multiplicities.

\subsection{Arithmetic proofs}
The Lean files check the arithmetic used to exclude the two
smallest degrees in genus three and to compare the possible roots
with the claimed minima. Use Lean 4.34.1 with the Mathlib revision
in \code{README.md}. Run \code{./verify.sh lean} when Mathlib is
already on the search path, or append the path to a configured
Mathlib project. Each of the ten files prints the axioms of its
principal declarations.

The first two genus-three files check the quartic and two-branch-point
arguments, including the weighted trace inequality and the sextic
enumeration. The other files certify the root comparisons. In
particular, writing \(u=(X-1)^2/X\) as in \eqref{eq:factor}, each
equation \(K_g(X)=0\) for \(X>1\) reduces to a strictly increasing
polynomial in \(u\) equal to a positive constant. The sign checks
at the rational endpoints of Table~\ref{tab:answers} give existence
and isolation. The genus-seven and genus-nine files also check the
extra factor in the upper-bound polynomials. These formal proofs
concern arithmetic, while the surface and graph arguments use the
separate finite computations described above.

\section*{AI declaration}
The author chose the problem, set the target statement and the
standards of verification, and directed the research. The work made
substantial use of AI systems for developing the proofs and programs,
independent review, literature searches and preparation of the
manuscript. The exact computations and formal arithmetic proofs can
be replayed as described in Section~\ref{sec:replay}. The author takes
full responsibility for the content of this paper.

\end{document}